\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,fancyhdr}
\usepackage[margin=28mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{petrol}{RGB}{6,81,92}
\usepackage[colorlinks=true,linkcolor=petrol,citecolor=petrol,urlcolor=petrol,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\newcommand{\AuthorName}{Sen Zhang}
\hypersetup{pdftitle={Rates in Peng's central limit theorem under variance uncertainty},pdfauthor={\AuthorName}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cP}{\mathcal P}
\newcommand{\cF}{\mathcal F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Ms}{\mathcal M}
\newcommand{\norm}[1]{\lVert#1\rVert}
\hypersetup{bookmarksdepth=1}
\allowdisplaybreaks[1]
\title{\bfseries Rates in Peng's central limit theorem\\under variance uncertainty}
\author{\AuthorName}
\date{December 26, 2026 \quad (revised December 31, 2026)}
\begin{document}
\maketitle
\begin{abstract}
In Peng's central limit theorem, the conditional law of each increment can be chosen from a fixed family of centered laws. We determine the worst error over bounded $1$-Lipschitz tests and families with fixed standard deviation endpoints $0<a\le b$ and third absolute moments bounded by $M\ge b^3$.
The sharp order is $n^{-1/2}(1+\log n)^{\max(1/2,\,1-3/p)}$, except at $a=b$ and $M=b^3$, where it is $n^{-1/2}$. Here $p/2$ is the positive self-similar exponent of the minimum volatility semigroup. The logarithmic power exceeds $1/2$ precisely when the variance ratio $b^2/a^2$ is greater than $\kappa_*=42.69355\ldots$. A fixed family of symmetric laws attains the lower bound for all large $n$. Outside the exceptional case, the construction exploits rare jumps whose sizes depend on the past. A uniform bound on absolute moments of order $3+\varepsilon$, with $\varepsilon>0$, gives an upper bound of order $\sqrt{(1+\log n)/n}$. If each signed third moment also vanishes, the optimal order is $n^{-1/2}$. For $a=0<b$, a comparison of stopping rules gives the bound $CM/(b^2\sqrt n)$. We also obtain sharp half-line rates for fixed endpoints and an $O(n^{-1/2}(1+\log n)^2)$ bound in fixed dimension under uniform ellipticity.
\end{abstract}

\section{The rates and their quantifiers}\label{intro}
A choice of conditional laws at each step can change the rate of normal approximation even when every available law is symmetric. We ask how large the error can be if only the two variance endpoints and a third absolute moment bound are specified. The answer depends on how effectively a controller can avoid a small interval. This probability enters through large jumps, whose contribution must be estimated at several spatial scales.

Let $\cP$ be a nonempty family of probability laws on $\R$ with
\begin{equation}\label{moments}
 \E_\mu Y=0,\qquad a^2=\inf_\mu \E_\mu Y^2,\qquad
 b^2=\sup_\mu \E_\mu Y^2,\qquad
 m_q=\sup_\mu \E_\mu |Y|^q,\qquad m_3<\infty .
\end{equation}
Here $Y$ is the coordinate variable and $a,b$ are nonnegative. Write $Tf(x)=\sup_{\mu\in\cP}\E_\mu f(x+Y)$.
Write $P_t f(x)=u(t,x)$ for the viscosity solution of
\[
 u_t=G(u_{xx}),\qquad G(z)=\tfrac12\max_{a\le\sigma\le b}\sigma^2 z,\qquad u(0,x)=f(x).
\]
For $n\ge1$ let $J=1+\log n$ and set
\begin{equation}\label{metric}
 D_n(\cP)=n^{-1/2}\sup_{f\ {\rm bounded},\ \Lip(f)\le1}|T^n f(0)-P_n f(0)|.
\end{equation}
This is the distance in Peng's central limit theorem \cite{Peng} for the sum divided by $\sqrt n$. Indeed $f(x)=\sqrt n\,\varphi(x/\sqrt n)$ gives a bijection of the test class with itself. Write $S_n$ for the sum of the selected increments. We use the unnormalized scale in the comparisons. We use $\asymp$ for two-sided bounds by positive constants for all sufficiently large $n$.

\begin{thm}[Positive lower variance]\label{main}
Fix $0<a\le b$ and $M\ge b^3$. Let $p$ be the unique positive exponent for which
\begin{equation}\label{profile}
 \min_{a\le\sigma\le b}\sigma^2\Phi''+z\Phi'+p\Phi=0,\qquad
 \Phi(0)=1,\qquad 0<\Phi(z)\le C e^{-c z^2}
\end{equation}
has a $C^2$ solution on $\R$. Put $\theta=\max(1/2,1-3/p)$. Over the families in \eqref{moments} with these endpoints and $m_3\le M$,
\[
 \sup_{\cP}D_n(\cP)\asymp J^\theta/\sqrt n
\]
unless $a=b$ and $M=b^3$, in which case the rate is $1/\sqrt n$. The constants may depend on $a,b,M$. Under the finite third moment convention of Section~\ref{rep}, a single family of symmetric laws attains the lower bound for all large $n$. The tests may depend on $n$. The inequality $p\le6$ holds exactly when
$b^2/a^2\le\kappa_*$, where
$42.693550578354<\kappa_*<42.693550578355$.
\end{thm}
\begin{thm}[Tail conditions]\label{tails}
Fix $0<a\le b$. With only a uniform moment bound $m_{3+\eps}\le M_{3+\eps}$, $\eps>0$, the bound is $D_n(\cP)\le C(a,b,\eps,M_{3+\eps})\sqrt{J/n}$. A fixed finite family of two-point laws attains this order whenever $a<b$ or $M_{3+\eps}>b^{3+\eps}$, assuming $M_{3+\eps}\ge b^{3+\eps}$. If in addition $\E_\mu Y^3=0$ for every $\mu$, the optimal order is $n^{-1/2}$.

Return to the third-moment budget $M$ in Theorem~\ref{main}. Suppose in addition that $\tau(r)=\sup_\mu \E_\mu[|Y|^3\ind_{\{|Y|>r\}}]\to0$. For a fixed such family,
\[
 D_n(\cP)=o(J^\theta/\sqrt n)
 \quad\text{if }p>6\text{ or if all third moments vanish}.
\]
Outside the single-law equality case of Theorem~\ref{main}, a fixed symmetric family in the finite-moment model with this tail condition can have $D_n(\cP)\ge c J^\theta/((1+\log J)\sqrt n)$ for all large $n$.
\end{thm}
\begin{thm}[Zero lower variance]\label{degthm}
If $a=0<b$, then $D_n(\cP)\le C m_3/(b^2\sqrt n)$ with a universal $C$. The family consisting of the zero step and the symmetric step of size $b$ attains order $b/\sqrt n$. With $b$ allowed to vary and $m_q\le1$, the supremum over degenerate families is of order $n^{1/q-1/2}$ for $q=3,4$. If $b=0$, $D_n=0$.
\end{thm}

For half-lines the corresponding orders for fixed endpoints are $J/\sqrt n$ when $a>0$ and $1/\sqrt n$ when $a=0<b$, subject to the same single-law exception in the first case (Section~\ref{half}). Section~\ref{multi} gives the uniformly elliptic multidimensional bound $C J^2/\sqrt n$. We leave its best logarithmic power open.

The proof of Theorem~\ref{main} has three parts. Section~\ref{upper} bounds the sum of squared local derivatives along each of two comparison paths. The cost of reaching a larger radius changes this square sum into a power of $J$. Section~\ref{waves} obtains the smaller exponent $1/2$ with nested periodic waves. For $p>6$, Section~\ref{sparse} constructs separated pulses and uses the same exponent $p$ to control the continuous cost of all levels together. Section~\ref{stopping} treats the loss of ellipticity by comparing stopping rules.

\subsection{Relation to earlier work}
Quantitative forms of Peng's theorem include \cite{SongStein,Krylov,Huang,SongEndpoint}. The endpoint bound of \cite{SongEndpoint} is of order $J/\sqrt n$ for $a>0$. We also use spatial Lipschitz regularity of $u_{xx}$ as in \cite{SongEndpoint}. Section~\ref{regular} derives the additional regularity of $u_{tx}$ needed near switches. We sum squared local derivatives along appropriate paths. The cost of spatial enlargement in this estimate is governed by a minimum probability, although the recursion takes a supremum. We use the self-similar solutions of Armstrong and Trokhimtchouk \cite{AT}. For small ball problems for controlled martingales see Armstrong and Zeitouni \cite[Section 2.3]{AZ}.

There is an important overlap with Sun \cite{Sun}. If $a=b$, the target is a single Gaussian $N$ and $D_n=\sup_\pi W_1(\mathcal L_\pi(S_n/\sqrt n),N)$ over adapted choices of increment laws. One can use either sign of the test, and truncate unbounded Lipschitz functions. Sun \cite[Theorem 1.1 and Proposition 4.2]{Sun} proves the square-root logarithmic rate, including a sharp asymptotic for bounded jumps, using predictable signs of a two-point law for the lower bound. Theorem 7.1 of that preprint also gives the upper bound under a conditional third moment bound at fixed variance. His example with jump bound $\sqrt2$, scaled to variance 2, uses the law on $-1,2$ with probabilities $2/3,1/3$ and its reflection. We make no priority claim for these results. Our symmetric lower bounds vary rare jumps with every third moment zero.

For a related formulation of the sublinear central limit theorem see \cite{FPSS,ZSG}. For multivariate martingale approximation by a single Gaussian see Bonis \cite{Bonis}. Section~\ref{multi} compares two upper expectations with a common covariance set, which may be non-singleton.

The logarithmic obstruction for half-lines at fixed conditional variance goes back to Bolthausen \cite{Bol}. We use the one-sided formula of Peng and Zhou \cite{PZ}.

For earlier embedding methods for stopping problems see Lamberton and Rogers \cite{LR}. For the approximation of Brownian stopping by an i.i.d.\ walk, Lamberton \cite[Theorem 1.1]{Lamb} obtains order $O(n^{-1/2})$ under a semiconvexity assumption on the bounded Lipschitz payoff and a fourth moment assumption on the steps. His Remark 1.3 discusses relaxing the payoff hypotheses. Theorem~\ref{degthm} treats the driftless, undiscounted problem uniformly over bounded 1-Lipschitz payoffs and adapted choices of laws with a third moment bound. The distinction between fixed and varying $b$ matters for the conjecture in \cite{Krylov}.

\subsection{Representation and conventions}\label{rep}
Take the weakly closed convex hull for bounded Lipschitz tests. The second moments are uniformly integrable, so the endpoints are attained and the family is compact. Absolute moment bounds pass by truncation. We use vanishing signed third moments on the original laws or, under uniform integrability, on their closure. Symmetry passes to weak limits.

For an abstract sublinear expectation with both upper means zero, take dominated linear supports on the space containing the indicated moments and bounded Lipschitz functions. Each support is positive and normalized. Its restriction to bounded Lipschitz functions is continuous from above at zero, by Dini's theorem on compact balls and the second moment bound on the complement. Daniell's theorem gives a probability law. Projection on a ball of radius $R$ gives errors at most $C m_3/R^2$ and $C m_3/R$ for linear and quadratic functions respectively. Supporting at quadratic forms and their negatives recovers the endpoints or, in higher dimension, the closed convex covariance set. Peng independence yields $T^n$ by iterated evaluation. Conversely this recursion defines a product upper expectation on Lipschitz cylinder tests, and also on cylinder functions satisfying
\[
 |F(x)-F(y)|\le C_F(1+|x|^2+|y|^2)|x-y|.
\]
Integration in the last variable and taking the supremum preserve this bound up to a constant. Our fixed heavy-tailed examples use this finite moment convention. If all polynomial moments are required, keeping only jump sizes up to $C\sqrt n$ at each horizon still proves the class lower bounds with constants depending just on the third moment bound and the endpoints. This truncation gives a family depending on $n$. A fixed symmetric family with a uniform fourth moment falls under the faster rate in Theorem~\ref{tails}.

Write $X_i$ for the position, $\cF_i$ for its available history, $\E_i$ for conditional expectation and $Y_i=X_{i+1}-X_i$. Extra past randomness is harmless. Maximizers for bounded continuous payoffs admit measurable selection by compactness and continuity. We use the representation \cite[Proposition 48]{DHP}
\begin{equation}\label{continuous}
 P_t f(x)=\sup_\sigma \E f\left(x+\int_0^t \sigma_s\,dB_s\right),
 \qquad a\le\sigma_s\le b ,
\end{equation}
over progressive controls. The lower semigroup is $P_t^- f=-P_t(-f)$. The formulas extend to continuous functions of at most quadratic growth by approximation on compact sets and uniform tail bounds. The quantity $\tau(r)$ does not increase on passing to the closed convex hull by lower semicontinuity of its integrand. Both semigroups preserve addition of spatial affine functions and contract the supremum norm. Positive constants $c,C$ may change from line to line and depend on the fixed endpoints and moment bounds.

The payoff $\dist(x,h\Z)$ vanishes on a walk from zero on $h\Z$ and has expectation at least $c h$ under a centered normal law with standard deviation at least $h$. Integrate over complete cells within two standard deviations. For $0\le a\le b$, $b>0$, use the symmetric law on $\{-b,b\}$ and its mixture with the zero step adjusted to variance $a^2$ to get $D_n\ge cb/\sqrt n$. Equality $a=b$ and $m_q=b^q$, $q>2$, forces $|Y|=b$ by Jensen's equality case and then fixes the sign probabilities.

\section{Interior estimates and changes of curvature}\label{regular}
Until Section~\ref{stopping}, $a>0$. Use $u=P_t f$, $v=u_x$, $w=u_{xx}$ and $q=u_t=G(w)$. The same estimates hold for the minimum semigroup by negation.

\begin{lem}\label{interior}
Suppose $|u|\le B$ in a unit parabolic cylinder, after subtracting a spatial affine function. In a fixed smaller cylinder separated from the time endpoints the adjusted solution satisfies
\[
 |v|+|w|+|q|+|q_x|+[q_x]_{\alpha,\alpha/2}\le CB,\qquad
 |q(t+h,x)-q(t,x)|\le CB |h|^{(1+\alpha)/2}
\]
for some $0<\alpha<1$. Also $v_t=q_x$.
\end{lem}
\begin{proof}
Apply the parabolic Evans--Krylov interior estimate to $-u$, whose operator is concave (see \cite[Theorem 2.3]{Goffi}). This gives continuous $v,w,q$ bounded by $CB$ in smaller cylinders. Spatial difference quotients at distance $\sqrt{|t-s|}$ give $|v(t,x)-v(s,x)|\le CB\sqrt{|t-s|}$. We explain the further differentiation across switches.

In the weak equation $v_t=(G(v_x))_x$ introduce the past exponential average
$h(v_h)_t+v_h=v$, initialized at $v(t_0)$ at an earlier interior time. Write $w_h=(v_h)_x$, $z_h=(v_h)_t$. Then $h|z_h|^2\le CB^2$ and $|w_h|\le CB$. Test with $\chi^2 z_h$ for a compactly supported smooth cutoff. Using $v_t=z_h+h(z_h)_t$ gives
\[
 \int \chi^2 z_h^2=h\int\chi\chi_t z_h^2
 -2\int\chi\chi_x q z_h-\int\chi^2 G(w)(w_h)_t .
\]
For fixed $h$, $z_h$ is locally in $L^2_t H^1_x$ with time derivative in $L^2_t H^{-1}_x$, so time convolution justifies integration by parts. Since $w-w_h=h(w_h)_t$, the last integrand before the minus sign dominates $\chi^2\partial_t\int_0^{w_h}G(s)\,ds$. Absorbing half the left side by Young's inequality gives $\int\chi^2 z_h^2\le CB^2$. Passage to the weak limit proves the interior $L^2$ estimate for $v_t$.

The time difference quotient $D=(v(t+h)-v(t))/h$ has the same interior $L^2$ bound by Jensen's inequality. It solves $D_t=(A D_x)_x$ with $A$ a secant slope of $G$ in $[a^2/2,b^2/2]$. On nested cylinders $Q_\rho\subset Q_R$ with $1/2\le\rho<R\le1$ after rescaling, test by $\chi^2 D|D|^{m-2}$, $m\ge2$, where $\chi$ vanishes on the parabolic boundary, is one on $Q_\rho$, and $|\chi_x|^2+|\chi_t|\le C/(R-\rho)^2$. Time averaging is admissible since $D$ is bounded for fixed $h$. With $g=\chi |D|^{m/2}$ this gives
\[
 \sup_t\int g^2+\iint g_x^2\le C m^2(R-\rho)^{-2}\iint_{Q_R}|D|^m .
\]
Use $\iint g^6\le4(\sup_t\int g^2)^2\iint g_x^2$ by the one-dimensional Sobolev inequality. The resulting $L^m$ to $L^{3m}$ factors $[C m^2/(R-\rho)^2]^{1/m}$ have finite product for $m=2\cdot3^j$ and successive radii $1/2+2^{-j-1}$. The parabolic De Giorgi--Nash--Moser estimate \cite{LSU} now gives uniform interior H\"older bounds. The locally uniform subsequential limit is necessarily $v_t=q_x$ in distributions, hence also classically.

Finally $(u(t+\ell)-u(t))/\ell$ solves $D_t=A_\ell D_{xx}$ with the same coefficient bounds and converges locally uniformly to $q$. Subtract $q(t,x)+q_x(t,x)(y-x)$ at a fixed base point. Upper and lower barriers at $(s,y)$ for the resulting function, in a fixed small forward cylinder, are
\[
 \pm CB\{\delta^{1+\alpha}+
 \delta^{\alpha-1}[(y-x)^2+b^2(s-t)]\}\ \pm o_\ell(1).
\]
The initial bound follows from the spatial expansion of $q$ and the lateral bound by enlarging $C$. Use $2A_\ell\le b^2$, let $\ell\downarrow0$ and set $\delta=\sqrt h$ at $(t+h,x)$.
\end{proof}

For $\Lip(f)\le1$ use the space, time and value scales $r=\sqrt k,r^2,r$ about $(k,x)$ with $k\ge1$. The oscillation after scaling is bounded by \eqref{continuous}. In particular
\begin{equation}\label{rough}
 |w|\le C/r,\quad |q_x|+\Lip_x(w)\le C/r^2,\quad
 |u(k+1,x)-u(k,x)-q(k,x)|\le C r^{-2-\alpha}.
\end{equation}
Here $w=G^{-1}(q)$ can have a corner. Let $k=n-i-1$ and call
$\E_i u(k,X_{i+1})-u(k+1,X_i)$ the gain. For any adapted centered steps of conditional variance $\sigma_i^2\in[a^2,b^2]$ and conditional absolute third moment at most $M$, the gain is
\begin{equation}\label{gain}
 \tfrac12\sigma_i^2 w(k,X_i)-q(k,X_i)+O(1/k)
\end{equation}
by Taylor's formula, and is $O(1)$ at $k=0$. For $k=0$ the entire gain is bounded by $2b$ in absolute value. All spatial expansions and curvature rules below concern $k\ge1$. A sign policy chooses an arbitrary endpoint law at $k=0$ (the symmetric step $\pm a$ in our constructions). For $k\ge1$ it chooses variance $b^2$ for $w\ge0$ and $a^2$ for $w<0$. It cancels the leading term. Thus $\norm{T^s f-P_s f}_\infty\le C(1+\log s)$ for integers $s\ge1$.

\subsection{Concentration and compensation}
For a final segment of length comparable to $r^2$, $r\ge1$, starting with any given history, a ball of radius $R\ge1$ has terminal probability at most
\begin{equation}\label{upperhit}
 C\{(R/r)^{a^2/b^2}+R^{-1}\}.
\end{equation}
Indeed, centered at the target, use
\[
 H(t,z)=\left(\frac{R^2}{R^2+t}\right)^{a^2/(2b^2)}
       \exp\left(-\frac{z^2}{2b^2(R^2+t)}\right).
\]
It dominates a positive constant on the initial ball and $H_t\ge\sigma^2 H_{zz}/2$ for all allowed variances. The third space and second time derivatives give cumulative Taylor error at most $C\sum_{k\ge0}(k+R^2)^{-3/2}\le C/R$.

Let $B_k$ consist of the points at which
\[
 r|q(k,x)|\le C_0 r^{-1/2},\qquad r^2 |q_x(k,x)|>r^{-\beta},
 \qquad r=\sqrt k .
\]
Take $C_0$ sufficiently large and $\beta>0$ sufficiently small. For every admissible path and integer $m\ge k/2$,
\begin{equation}\label{bad}
 \Prob(X_m\in B_k)\le C r^{-c}.
\end{equation}
Condition at the start of the last $\lceil k/2\rceil$ steps. The displacement exceeds $r^{1+\gamma}$ with probability at most $C r^{-2\gamma}$. In the remaining region use coordinates $x=rz$ and the function $r q(k,rz)$, whose derivative has bounded $\alpha$-H\"older norm. Divide into $O(r^{\gamma+\beta/\alpha})$ cells of length at most $c_0 r^{-\beta/\alpha}$. A cell meeting the bad set has derivative of constant sign and modulus at least $r^{-\beta}/2$. Its bad points lie in one interval of original length $C r^{1/2+\beta}$. Applying \eqref{upperhit} to each gives the bound
\[
 C\{r^{-2\gamma}+r^{\gamma+\beta/\alpha}
 (r^{-(1/2-\beta)a^2/b^2}+r^{-1/2-\beta})\}.
\]
Choose $\gamma,\beta$ small.

Let $\mathcal R(t,x,y)$ denote the spatial Taylor remainder of order two for $u$ at $x$ with increment $y$. Set $d=(G^{-1})'(q)q_x$, taking either slope at zero. For $|y|\le C_1\sqrt r$,
\begin{equation}\label{cubic}
 |\mathcal R(k,x,y)-dy^3/6|\le
 C r^{-2}|y|^3(r^{-\beta}+\ind_{B_k}(x)).
\end{equation}
Indeed if the first test for $B_k$ fails, $q$ keeps its sign on the segment by \eqref{rough} with $C_0$ chosen for $C_1$. Integrate the linear expansion of $q$ twice after applying the fixed slope. Its relative error on this scale is $O(r^{-\alpha/2})$ in the units $r^{-2}|y|^3$. For small $|q_x|$ the Lipschitz bound on $G^{-1}$ and the same expansion suffice even through zero. Take $\beta\le\alpha/2$. Elsewhere use \eqref{rough}.

In particular, along any such path the total expected absolute cost of the \emph{conditional} Taylor remainders of symmetric components supported in a common interval $[-D,D]$ is $O_D(1)$. The components may be chosen predictably, weighted by probabilities, and need no individual lower variance bound. Indeed the cubic integrates to zero, \eqref{bad} applies to the actual steps when $k<n/2$, and $\sum_{n/2\le k<n}1/k=O(1)$. The same conclusion holds for any centered laws with zero third moment and uniformly bounded $(3+\eps)$-moment, by using $\E[|Y|^3\ind_{\{|Y|>\sqrt r\}}]\le C r^{-\eps/2}$ on the rest, including the cubic. This proves the corresponding upper bound in Theorem~\ref{tails} by using the optimal policy and the sign policy. Time remainders in \eqref{rough} always have bounded sum.

\section{Minimum probabilities and the upper rate}\label{upper}
\subsection{The exponent}
For $F(H)=-\min_{\sigma}\sigma^2H/2$, the difference $F(H+K)-F(H)$ for $K\ge0$ lies between $-b^2K/2$ and $-a^2K/2$. This operator is positively homogeneous. Theorems 1.1 and 1.2 of \cite{AT} give existence and uniqueness in \eqref{profile} and, for every nonzero nonnegative smooth compactly supported $\phi$,
\begin{equation}\label{ATeq}
 \Psi(t,x)=t^{-p/2}\Phi(x/\sqrt t),\qquad
 t^{p/2}(P^-_t\phi)(z\sqrt t)\longrightarrow c_\phi\Phi(z)
\end{equation}
locally uniformly in $z$, with $c_\phi>0$. Here $\Psi$ solves the minimum equation. Reflection gives evenness. Interior estimates give Gaussian upper bounds also for $|\Phi'|,|\Phi''|$, with a smaller exponent. We have $\Phi(z)\ge c e^{-C z^2}$ by evolving from time $1/2$. In a Brownian time change the final clock lies in $[a^2/2,b^2/2]$. Require Brownian motion at the first possible time to lie within $1/2$ of $-z$, and its subsequent oscillation from that position to be less than $1/2$ up to the last possible time. A constant volatility in \eqref{ATeq} gives $p\ge1$. We also have $p\le b^2/a^2$. Indeed \cite[Theorem 1.2]{AT} applies to Gaussian initial data as well. For the datum $\exp(-x^2/(2a^2))$ use the subsolution
\[
 (1+t)^{-b^2/(2a^2)}\exp[-x^2/(2a^2(1+t))].
\]
For every $\sigma$ the difference between its time derivative and $\sigma^2/2$ times its second spatial derivative is nonpositive, by $\sigma^2\le b^2$ in the constant term and $\sigma^2\ge a^2$ in the quadratic term after factoring out the function. Compare at zero and let $t$ tend to infinity. Scaling and set inclusion imply that $p$ depends only on $b/a$ and is nondecreasing in this ratio.

To locate $p=6$, observe that $D=z\Phi'+p\Phi$ is positive at zero, and $D'=(1+p)\Phi'<0$ at any positive zero. A positive profile decreasing to zero cannot stay strictly concave, so there is exactly one positive inflection point. The inner and outer standard deviations are $b$ and $a$ respectively. At $p=6$, the inner function in units of $b$ solves $W''+zW'+6W=0$ with $W(0)=1,W'(0)=0$. Write $x_*$ for the first positive zero of $h=-W''/6$, solving $h''+zh'+8h=0$. The decaying outer branch in units of $a$ is proportional to
\[
 V(z)=e^{-z^2/2}(z^5-10z^3+15z),\qquad
 V''(z)=ze^{-z^2/2}(z^6-21z^4+105z^2-105).
\]
The independent solution $V(z)\int^z e^{-s^2/2}/V(s)^2\,ds$ on the tail decays only algebraically. Let $y_*$ be the largest positive zero of $V''$. The switch must satisfy $b x_*=a y_*$ by uniqueness of the inflection. Conversely $6W(x_*)=-x_*W'(x_*)>0$, and $V>0$ beyond $y_*>3.7$. Matching the values matches both derivatives since $z\Phi'=-6\Phi$ and $\Phi''=0$ at the join. Thus monotonicity and uniqueness of equality give $\kappa_*=(y_*/x_*)^2$.

For reproducibility, bisect $[1/2,3/5]$ for $h$ and $[37/10,4]$ for the sextic factor, each 60 times with rational arithmetic. For $h$ use $t_0=1$,
$t_k=-(2k+6)z^2 t_{k-1}/((2k-1)2k)$.
The sums through 29 and 28 bracket $h$ and have the same strict sign at every midpoint. The derivative series alternates with decreasing magnitudes up to $3/5$, starting negative. The sextic is increasing beyond $3.7$. Squaring the lower and upper quotients of the final intervals gives the enclosure in Theorem~\ref{main}.

\subsection{Comparing radii and times}
Write $\Ms_r h(x)=\sup_{|y-x|\le r}|h(y)|$, $\zeta(r)=(1+\log r)/r$. For every admissible discrete policy, given the history at a starting point $x$, a target $y$ within $LR$ satisfies
\begin{equation}\label{hit}
 \Prob_x(|X_T-y|\le r)\ge c_L(r/R)^p-C\zeta(r)
 \quad (1\le r\le R,\ T\asymp R^2).
\end{equation}
Here and below constants can depend on fixed comparison factors. Apply \eqref{ATeq} after scaling with $0\le\phi\le1$ supported on $[-1,1]$ and positive near zero. For bounded $T/r^2$ the Brownian event used above suffices. The continuous minimum for $\phi((\cdot-y)/r)$ is therefore at least $c_L(r/R)^p$. The discrete shortfall for remaining times $k<r^2$ is at most $C\zeta(r)$ by \eqref{gain} with Lipschitz constant $C/r$, applied by negation. For $k\ge r^2$ the minimum lies between zero and a constant-volatility Gaussian average, hence is at most $Cr/\sqrt k$ throughout the time interval $[k/2,2k]$. Rescaling Lemma~\ref{interior} bounds the Lipschitz constant of its second derivative by $Cr/k^2$ and the time remainder by $Cr/k^{2+\alpha/2}$. The leading gain for the minimum is nonnegative. Summing proves \eqref{hit}. In particular any fixed proportional ball at bounded scaled distance has probability bounded below for large $R$.

\begin{lem}\label{transfer}
Let $0\le h\le1$ be continuous or a closed-set indicator. For time indices $i,j$ of the path with $i\ge1$, $1\le r\le R$ and $|j-i|\le R^2$,
\begin{equation}\label{trans}
 \E\Ms_R h(X_j)\le C(R/r)^p\{\E\Ms_r h(X_i)+\zeta(r)\}+C R^2/i .
\end{equation}
\end{lem}
\begin{proof}
Let $F(R)$ maximize the left side over the allowed $j$. If $4R^2\le i$, condition at $s=i-\lceil3R^2\rceil$. Choose a maximizer of $h$ within $(L+1)R$ of $X_s$ (approximate by a countable dense set for continuous $h$, or use a nearest point when the closed set meets the ball, with zero maximum otherwise). Applying \eqref{hit} gives
\[
 \E\Ms_{(L+1)R}h(X_s)\le C_L(R/r)^p\{\E\Ms_r h(X_i)+\zeta(r)\}.
\]
Over the next at most $5R^2$ steps the chance of any jump larger than $R$ is at most $C/R$. With these jumps replaced by zero the conditional tail of the displacement beyond $lR$ is at most $Ce^{-cl}$. Indeed each truncated step has conditional mean bounded in modulus by $M/R^2$ and conditional second moment bounded by $b^2$. Its exponential moment at either sign of $1/R$ is at most $\exp(C/R^2)$ by Taylor expansion. Splitting into distances up to $LR$ and dyadic annuli outside yields
\[
 F(R)\le C_L(R/r)^p\{\E\Ms_r h(X_i)+\zeta(r)\}
 +C\sum_{m\ge0}e^{-c2^m L} F(2^{m+2}LR).
\]
The enlarged radii cover the time shift to $s$. The constant in the sum is independent of $L$, and $1/R\le\zeta(r)$. Choose $L$ so that the sum of the coefficients weighted by $(2^{m+2}L)^{\max(p,2)}$ is less than $1/2$. Induct on $\max(0,\lceil\log_2(\sqrt i/R)\rceil)$, starting with $F\le1$ for $4R^2>i$.
\end{proof}

\subsection{A sum of squares along two policies}
Use either a Bellman optimal policy for $T^n f$ or any sign policy. If $i<j<n$, $s=n-i$, $t=n-j$, then
\begin{equation}\label{mart}
 |\E_i v(t,X_j)-v(s,X_i)|\le C\sqrt{(1+\log s)/\sqrt t}.
\end{equation}
In fact $|\E_i u(t,X_j)-u(s,X_i)|\le C(1+\log s)$ by \eqref{gain} for the sign policy, and by the discrete value identity and the rough comparison at the two ends for the optimal policy. For either policy, keeping the same increments and translating both positions by $z$ gives the upper inequality by \eqref{gain}. Subtract, use $|w|\le C/\sqrt t$ at both ends, and optimize over both signs and the magnitude of $z$.

Take $r_l=2^l$, $i_l=n-r_l^2$, $0\le l\le l_*$ where $16r_{l_*}^2\le n$ and $l_*$ is maximal. Small $n$ are covered by increasing constants. Write
\[
 V_l=v(r_l^2,X_{i_l}),\qquad
 h_l(x)=\sup_{r_l^2\le t\le4r_l^2}\big(r_l |w(t,x)|+r_l^2 |q_x(t,x)|\big),\qquad
 A_l=\Ms_{r_l} h_l.
\]
Since $|V_l|\le1$, expanding the squares and telescoping using \eqref{mart} gives
\[
 \sum_{l=1}^{l_*}\E|V_{l-1}-V_l|^2\le1+C\sum_{l\ge1}\sqrt{(1+l)/2^l}\le C.
\]
We claim
\begin{equation}\label{squares}
 \sum_{l=0}^{l_*}\E A_l(X_{i_l})^2\le C .
\end{equation}
For $l\ge1$ set $r=r_l$, $x=X_{i_l}$, $d=V_l$, $t_0=r^2/4$. Then
\[
 A_l(x)^2\le C\sum_{m\ge1} e^{-c m^2}
            \sup_{|y-x|\le mr}|v(t_0,y)-d|^2 .
\]
Indeed subtract the affine function of slope $d$ through $(x,u(t_0,x))$. On the $m$th annulus the absolute initial remainder divided by $r$ is bounded by $m$ times the displayed supremum before squaring. Gaussian tails in \eqref{continuous} on bounded scaled times control the scaled values on a slightly enlarged cylinder by Cauchy--Schwarz. Apply Lemma~\ref{interior}, absorbing polynomial factors into the Gaussian weight.

Put $W(z)=\sup_{|y-z|\le r}|v(t_0,y)-v(t_0,z)|$. Chaining in increments at most $r$ bounds the unsquared supremum by $|v(t_0,x)-d|+(m+1)\Ms_{(m+1)r}W(x)$. Apply \eqref{trans} to $W^2/4$ at $i=j=i_l$. Since $\Ms_r W(x)\le2\sup_{|y-x|\le2r}|v(t_0,y)-d|$, this yields
\[
 \E A_l(x)^2\le C\E\sup_{|y-x|\le2r}|v(t_0,y)-d|^2+C\zeta(r)+Cr^2/n .
\]
For fixed $0<\eta<1/8$ and $r$ large enough, a ball of radius $\eta r$ about a maximizing point is hit at $i_{l-1}$ with conditional probability at least $c_\eta$ by \eqref{hit}. On this event the derivative differs from its value at that point by at most $2\eta\Ms_{3r}h_{l-1}(x)$. Square and average \emph{on the event}, then divide by its probability. The supremum squared is bounded by
\[
 C_\eta \E_{i_l}|V_{l-1}-V_l|^2+
 8\eta^2 \Ms_{3r}(h_{l-1}^2)(x).
\]
The second coefficient is independent of the hitting probability. Transfer its expectation by \eqref{trans} to $i_{l-1}$ at radius $r/2$, using boundedness of the $h_l$. Choose $\eta$ small enough to absorb half the sum, handle finitely many initial scales directly, and sum to obtain \eqref{squares}.

\subsection{Large increments including the critical exponent}
Define $P_*=\max(6,p)$ and
$e_l^2=\E A_l(X_{i_l})^2+\zeta(r_l)+r_l^2/i_l$, so that $\sum_l e_l^2\le C$. Uniformly for $|i-i_l|\le C_0 r_l^2$,
\begin{align}
 \E A_l(X_i)^2&\le C e_l^2,\label{local}\\
 \E\sup_{d\ge0} 2^{-3d}\Ms_{C_1 2^d r_l}h_l(X_i)&\le C(e_l^2)^{3/P_*} .\label{layer}
\end{align}
Here $d$ is an integer. The first assertion follows from Lemma~\ref{transfer} with enlarged fixed factors. For the second divide $h_l$ by a constant to make it at most one, and denote its radius-$r_l$ maximum at $X_{i_l}$ by $H$. By \eqref{trans} on closed superlevel sets, the tail probability at $0<t\le1$ of the rescaled supremum is at most
\[
 C\sum_{2^{3d}\le1/t}
 \left[2^{dP_*}\{\Prob(H\ge t2^{3d})+\zeta(r_l)\}
                       +2^{2d}r_l^2/i_l\right]\le Ct^{-P_*/3}e_l^2 .
\]
In the probability term sum first for each outcome to get $C(H/t)^{P_*/3}$, and use $H^{P_*/3}\le H^2$. Integrating the minimum with 1 proves \eqref{layer}, also at equality $p=6$.

For $k=n-i-1\in[r_l^2,4r_l^2)$, $r=r_l$, we need the supremum of $r^2|\mathcal R(k,x,y)|/|y|^3$ at $x=X_i$. The contribution to the absolute spatial error is at most this supremum times $M/r^2$. For $0<|y|\le r$ the supremum is bounded by $C A_l(x)$. By \eqref{local} its total expected cost is $O(\sum_l e_l)=O(\sqrt J)$, since each block has at most $3r^2$ steps. For $2^m r\le |y|\le2^{m+1}r$, $m\ge0$, $R=2^m r$, $m+l\le l_*$ the quotient is at most
\begin{equation}\label{extend}
 C\left[2^{-m}h_l(x)+2^{-2m}\sum_{j=0}^m h_{l+j}(x)
 +\sum_{j=0}^m 2^{j-3m}\Ms_{2R}h_{l+j}(x)\right].
\end{equation}
The quadratic term gives the first summand. Extend time to $4R^2$. Integrate $v_t=q_x$ at $x$ for the slope change and $|u_t|\le C|w|$ at both endpoints for the value changes, giving the second and third summands. At the final time use the first-order Taylor remainder with the curvature bound in the third summand at $j=m$. For $m+l>l_*$ use $C2^{-m}$ directly by Lipschitz continuity and \eqref{rough}, with bounded total cost. Remaining times $k=0$ and $k\ge4r_{l_*}^2$ likewise cost $O(1)$.

Sum the first two terms of \eqref{extend} over $m$ and then $l$ using \eqref{local}, at cost $O(\sqrt J)$. For the third keep the supremum over $m$ inside the expectation. It is bounded up to a constant by
\[
 \sum_{j=0}^{l_*-l}2^{-2j}
 \sup_{d\ge0}2^{-3d}\Ms_{2^{d+1}r_{l+j}} h_{l+j}(X_i).
\]
Since $|i-i_{l+j}|\le5 r_{l+j}^2$, \eqref{layer} gives total cost at most $C\sum_l(e_l^2)^{3/P_*}\le CJ^{1-3/P_*}$. The gains telescope for the optimal and sign policies, proving the upper bound of Theorem~\ref{main}.

\subsection{Dependence on moments}
In fact the upper bound is $C(a/b)(M/b^2)J^\theta/\sqrt n$. Divide by $b$, set $m=M/b^3$, and take blocks of length $L=\lceil m^2\rceil$. Any block sum divided by $\sqrt L$ has the original scaled variance bounds, attained by constant endpoint choices. Its absolute third moment is universally bounded. Indeed for partial sums $S_i$, Taylor's inequality for $|x|^3$ gives
$\E |S_L|^3\le C\sum_{i<L}(\E|S_i|+m)\le C(L^{3/2}+Lm)$.
The family $\mathcal B_L$ of scaled block laws generated by adapted choices represents the $L$-step operator by dynamic programming. For $q=\lfloor n/L\rfloor\ge1$ use $g(x)=f(\sqrt L x)/\sqrt L$ for both a block of the scaled walk and the continuous semigroup. This gives
\[
 D_n(\cP)/b\le\sqrt{qL/n}\, D_q(\mathcal B_L)+2\sqrt{(n-qL)/n}
 \le C(a/b)mJ^\theta/\sqrt n .
\] Omitted steps and the continuous time difference cost at most $2\sqrt{L/n}$ in scaled normalized units. For $n<L$ use the trivial bound 2.

A uniform extra moment makes the large-jump cost per block of times at most $C r_l^{-\eps}$ by \eqref{rough}. Even for finitely many generators with just third moments one can sum the bound $C\sum_\mu r_l\E_\mu[|Y|^2\ind_{\{|Y|>r_l\}}]$ over the original generators and all scales, using Lipschitz continuity for those increments and $\sum_{2^l<|Y|}2^l\le2|Y|$.

For $\tau(r)\to0$, the estimate from \eqref{extend} on all blocks $l\ge l_0$ gains the prefactor $\tau(2^{l_0})$ in place of $M$, while earlier blocks cost $O(l_0)$. This gives $o(J^\theta)$ for the large jumps. The small-jump cost is already of smaller order if $p>6$. If all third moments vanish, subtract $dy^3/6$ from $\mathcal R$ over \emph{all} increments. For $|y|\le\sqrt r$ use \eqref{cubic} and \eqref{bad}. For $\sqrt r<|y|\le r$ charge the original remainder, and for all $|y|>\sqrt r$ charge the cubic, at combined conditional cost $C r^{-2}\tau(\sqrt r)A_l(X_i)$. By \eqref{local} their sum in expectation is bounded by $C(\sum_l\tau(\sqrt{r_l})^2)^{1/2}=o(\sqrt J)$. This proves the remaining upper bounds of Theorem~\ref{tails}.

\section{A square-root logarithmic lower bound}\label{waves}
\subsection{Two choices of laws}
Always include the symmetric steps $\pm a,\pm b$. For the symmetric construction take $M>a^3$, $0<\gamma<\min(1,M-a^3)$, and all $R\ge R_0>\max(b,1)$ for $R_0$ sufficiently large. Use a decreasing or constant Borel function $0<\omega(R)\le1$, and set
\begin{equation}\label{rare}
 \delta_R=\gamma\omega(R)R^{-3},\quad
 c_R^2=\frac{a^2-\delta_R R^2}{1-\delta_R},\qquad
 Y=\begin{cases}
 \pm R&\text{with total probability }\delta_R,\\
 \pm c_R&\text{with total probability }1-\delta_R .
 \end{cases}
\end{equation}
The signs are equiprobable. This law has variance $a^2$, $0<c_R\le a$ and absolute third moment at most $a^3+\gamma$. It works even for $M=b^3$ if $a<b$. At negative curvature the symmetric large jump contributes to the gain exactly
\begin{equation}\label{premium}
 \delta_R\left\{\frac{u(k,x+R)+u(k,x-R)}2-u(k,x)-\tfrac12 R^2 w(k,x)\right\}
\end{equation}
apart from the bounded component's spatial remainder and the time remainder. Together with all ordinary symmetric sign steps those remainders cost $O(1)$ by Section~\ref{regular}. We use $\omega=1$ or $\omega(R)=1/(1+\log(1+\log R))$. In the latter case $\tau(r)\to0$, and both constructions below use only $R\le C\sqrt n$.

For the finite family in Theorem~\ref{tails} instead add $aY_0$ and its reflection, with $Y_0$ taking $D,-1/D$ with probabilities $1/(1+D^2),D^2/(1+D^2)$. Its variance is 1 and third moment is $D-1/D$. Taking $D>1$ close enough to 1 meets any of the stated moment budgets.

\subsection{Nested periodic tests}
Use the following rescaling of Song's function \cite[Equation (2.5) and Proposition 2.1]{SongWave}. Let $\psi$ have period $P=\pi(a+b)$, equal $\cos(z/a)$ on $[-\pi a/2,\pi a/2]$, and equal $-(b/a)\sin((z-\pi a/2)/b)$ on the next interval of length $\pi b$. Values and the first two derivatives match, so
\[
 G(\psi'')=-\psi/2,\qquad P_t\psi=e^{-t/2}\psi .
\]
Take a large fixed integer $L$, $N=\lfloor\log n/(4\log L)\rfloor$, $r_j=\sqrt n L^{-j}$, $A=\eps/\sqrt N$. Thus $r_N\ge n^{1/4}$. Choose a smooth cutoff $0\le\chi\le1$, equal to 1 on $[-1/2,1/2]$ and zero outside $[-3/4,3/4]$, and a smooth probability kernel $\rho_r$ supported on $[-r,r]$ obtained by dilation. Set
\[
 f_0=0,\qquad f_j(x)=f_{j-1}(x)+A r_j\psi(x/r_j)
  \chi((\rho_{r_j}* f'_{j-1})(x)),\qquad f=f_N .
\]
For $\eps$ small, induction gives
\begin{equation}\label{nested}
 \norm{f'_j}_\infty\le1,\qquad
 \norm{f''_j}_\infty\le CA/r_j,\qquad
 \norm{f-f_j}_\infty\le CA r_j/L.
\end{equation}
Indeed the first two derivatives of the cutoff factor are bounded by $C/r_j,C/r_j^2$ using the preceding Lipschitz bound. The increment has derivative bounds $CA, CA/r_j$. Wherever it can affect the slope the old slope has modulus at most $3/4+CA/L$. The last estimate is a geometric sum.

Fix $j$, $r=r_j$ and any $x_0$. Subtract the tangent $\ell$ of $f_{j-1}$ at $x_0$ and set
$U(t,z)=(u(r^2 t,x_0+rz)-\ell(x_0+rz))/(Ar)$.
Then $|U(t,z)|\le C(1+z^2/L)$ up to $t=5$ by \eqref{nested} and the second moment bound. In particular
\begin{equation}\label{slopes}
 |v(r^2t,x)-f'_{j-1}(x)|\le CA\quad (1\le t\le4)
\end{equation}
by Lemma~\ref{interior} at each center. If $|f'_{j-1}(x_0)|\le1/3$ then
\[
 |U(t,z)-e^{-t/2}\psi(x_0/r+z)|\le C(1+z^2)/L
 \qquad(0\le t\le4).
\]
At time zero this follows because the smoothed slope changes from the central slope by at most $CA(1+|z|)/L$. Then use comparison and the second moment bound. On fixed compact subsets at interior times the second derivatives converge uniformly to those of the corresponding waves as $L\to\infty$ by central differences and the uniform interior estimates.

For $1\le k/r^2\le2$ there is consequently an interval of radius $d r$ within distance $Cr$ of $x_0$ where $w(k,x)\le-c A/r$. In the symmetric construction center it at a nearest peak. For a large fixed $D_1$, the braces in \eqref{premium} with $R=D_1r$ are at least $cAr$ there. Indeed for a pure wave the negative curvature times $D_1^2$ dominates the bounded oscillation. Choose $d$ small, then $D_1$ large, then $L$ large. In the finite construction center the interval instead at phase $\pi a/4$ modulo $P$. The solution satisfies the constant-coefficient heat equation on a slightly larger scaled neighborhood of negative curvature, so interior heat estimates give
$|u_{xxx}|\ge cA/r^2$, $|u_{xxxx}|\le CA/r^3$ there, shrinking the interval if necessary. Choose the skew law with third moment of the same sign as $u_{xxx}$. The spatial remainder in expectation is then at least $cA/r^2$ for all sufficiently large $n$.

\subsection{Frequency of the gains}
In the disjoint windows $r_j^2\le k\le2r_j^2$ use the indicated laws on the good intervals whenever $|f'_{j-1}(X_{s_j})|\le1/3$, where $s_j=n-\lfloor4r_j^2\rfloor$ and $x_0=X_{s_j}$. Elsewhere follow the ordinary symmetric sign policy. All choices are measurable, with ties resolved to the left. In particular the resulting policy is a sign policy. Write $s_0=0$, $V_j=v(n-s_j,X_{s_j})$. Then
$\E|V_j-V_{j-1}|^2\le CA^2$.
For $j\ge2$ compare both slopes with $f'_{j-2}$ at the corresponding positions using \eqref{slopes} and \eqref{nested}. Its Lipschitz constant is at most $CA/r_{j-2}$ and the expected squared displacement at most $4b^2 r_{j-1}^2$. At the first scale $|V_1|\le CA$ and $|V_0|\le CA$ by $\norm f_\infty\le CA r_1$ and the interior bound. Expanding the square and using \eqref{mart} gives
\[
 \max_j\E|V_j|^2\le C N A^2+C N\sqrt{J/r_N}\le C\eps^2+o(1).
\]
By \eqref{slopes}, choosing $\eps$ small ensures that the slope condition at each $s_j$ holds with probability at least $1/2$. From there to the start of any specified step in its window are order $r_j^2$ steps. By \eqref{hit} each such step has a probability bounded below of using the selected law. In \eqref{premium} the selected term is at least $c\delta_{D_1r}Ar\ge c'A\omega(C\sqrt n)/r^2$. Summing over order $r^2$ steps per window, or using the skew gain, gives
\[
 T^n f(0)-P_n f(0)\ge c N A\,\Omega_n-C ,
\]
where $\Omega_n=\omega(C\sqrt n)$ in the symmetric case and $\Omega_n=1$ in the finite case. This gives the lower bound for $p\le6$ and the finite-family assertion at every ratio.

\subsection{An obstruction to a derivative averaging argument}
Even at the penultimate time scale, a bound of the form
$|\E g'(X_m/\sqrt n)|\le C\|g\|_\infty$ need not hold for $g=(P_s\varphi)''$, $\Lip(\varphi)\le1$.
Take $s=1/n$, $m=n-2$, $a=1$, $b=2$, $\lambda=P\sqrt n$ and
$\varphi(x)=\psi(\lambda x+z_0)/(\lambda\norm{\psi'}_\infty)$.
For a symmetric unit walk the sampled phases equal $z_0$ modulo $P$. Since $g(x)=\lambda e^{-P^2/2}\psi''(\lambda x+z_0)/\norm{\psi'}_\infty$, choose a smooth phase with $\psi'''(z_0)\ne0$. The ratio equals $\lambda|\psi'''(z_0)|/\norm{\psi''}_\infty$. For an everywhere smooth example one can use $a=b=1$.

Even with Gaussian choices of variances 1 and 4 take $\lambda=\sqrt n$, and write $H$ for the almost everywhere derivative of $\psi''$, $K_s$ for Gaussian convolution of variance $s$. Take unit variance for $n-3$ steps, then maximize between $K_1H$ and $K_4H$ at the current phase. The phase before this choice tends to uniform modulo $P$ by Fourier coefficients. The limiting mean of the selected convolution is $\norm{K_1H-K_4H}_{L^1(0,P)}/(2P)>0$ since $H$ has mean zero and a nonzero nonconstant Fourier mode. The final phase misses all junctions almost surely. Again the ratio grows on the scale $\sqrt n$.

\section{The lower bound above the threshold}\label{sparse}
Suppose $p>6$. We use only the symmetric laws of \eqref{rare} and the two baseline steps. The main difficulty is to obtain gains on many scales while charging the continuous maximum for the \emph{same} payoff. We first estimate all losses with a single continuous control and then add a small smooth function to make the low endpoint usable.

\subsection{Separated pulses}
For a large fixed power of two $B$ let
\[
 N=\left\lfloor\frac{\log n}{8\log B}\right\rfloor,\quad
 L_j=2^{\lfloor(\log_2 n)/2\rfloor}B^{-j},\qquad
 r_j=\lambda L_j,\quad 1\le j\le N ,
\]
where $\lambda=2^{-\lceil\log_2(N^{1/p}/\eps)\rceil}$, so $\eps N^{-1/p}/2<\lambda\le\eps N^{-1/p}$. For large $n$, all $L_j,r_j$ are integers, $L_N\ge n^{3/8}/2$ and $r_N>n^{1/3}$. Choose an even piecewise linear $f_*$ with values $\xi,-1,-1,0$ at $0,1,3,4$, affine between those points and zero beyond 4, with $0<\xi<1$ small. Start with $C_1=L_1\Z$. For $j>1$ retain in $C_j$ precisely those points $z$ of $L_j\Z$ which, for every $l<j$, satisfy
\begin{equation}\label{guard}
 \begin{split}
 \dist(z,C_l)&\ge K[r_l+L_j\sqrt{1+\log(L_l/L_j)}],\\
 \dist(z,G_l)&\ge4L_j,\qquad G_l=L_l\Z+\{-L_l/4,L_l/4\}.
 \end{split}
\end{equation}
For an empty level take distance infinity, zero potential and ordinary baseline steps. Put
\[
 d_j(x)=\dist(x,C_j),\qquad
 f_j(x)=r_j\sum_{z\in C_j} f_*((x-z)/r_j),\qquad f=\sum_{j=1}^N f_j.
\]
All sets are $L_1$-periodic and the supports of the individual pulses are disjoint for $K>10$ and $\lambda$ small. Thus $f$ is bounded and $2$-Lipschitz.

Choose $\xi$ small enough that
\begin{equation}\label{negative}
 P_{r_j^2}f_j(x)\le-c r_j\ind_{\{d_j(x)\le r_j\}},\qquad
 P_s f_j(x)\le0\quad\text{if }s\ge r_j^2\text{ or }d_j(x)\ge2r_j .
\end{equation}
In units of $r_j$, from any point within 2 of a center, the time-changed Brownian path has probability bounded below to be in a negative plateau at all clock times in $[a^2,b^2]$. It suffices to reach its middle portion at $a^2$ and stay there within a fixed margin. At distance 2 one can stay on the plateau throughout $[0,b^2]$ with uniformly positive probability. Choose $\xi$ less than half both probability bounds. From outside, for horizons at most $r_j^2$, condition at first contact with distance $2r_j$ since any path ending positive must make contact. This proves the short-time assertions, and the semigroup property gives the rest.

\subsection{One control for the total cost}
For $s>0$ and $s<r_l^2$, every control starting at $x$ gives
\begin{equation}\label{short}
 \E|f_l(Z_s)|\le Cr_l\exp[-c(d_l(x)-4r_l)_+^2/s]
\end{equation}
by the exponential martingale bound, where $Z$ denotes the controlled position. For $s\ge r_l^2$, put
\begin{equation}\label{potential}
 W_l(t,x)=C_0 r_l^{p+1}\sum_{z\in C_l}\Psi(t+D r_l^2,x-z),
 \qquad t_l=\min(s,\beta^2 L_l^2).
\end{equation}
Here $t$ is remaining time, and $\lambda<\beta<1$ for large $n$. At $t=r_l^2$ this dominates the expected terminal cost for \emph{every} remaining control. Indeed \eqref{short} holds also at equality. The nearest term in \eqref{potential} is at least
$c C_0 r_l(1+D)^{-p/2}\exp[-C d_l(x)^2/((1+D)r_l^2)]$.
Take $D$ large enough to dominate the tail beyond $8r_l$, then $C_0$ large enough for both regions. For $r_l^2\le t\le\beta^2L_l^2$, spacing and the Gaussian bound imply
\begin{equation}\label{potentialbound}
 W_l(t,x)\le C r_l^{p+1}t^{-p/2}e^{-c d_l(x)^2/t}.
\end{equation}
In particular the upper end has supremum at most $C_\beta\lambda^{p+1} L_l$.

Use a level only while $r_l^2\le t\le t_l$. At each active center $z$ prescribe a volatility minimizing $\sigma^2\Psi_{xx}(t+D r_l^2,x-z)$ on the interval
\[
 |x-z|\le A_0\sqrt t\sqrt{1+\log(L_l/\sqrt t)} .
\]
These intervals are disjoint. First choose $A_0$ large, then $\beta$ small, then $K$ large. At the same level use $2A_0\beta\sqrt{1+\log(1/\beta)}<1/2$. For $l<m$ the sum of the radii is bounded by
$2A_0\beta L_m\sqrt{1+\log(1/\beta)+\log(L_l/L_m)}$
by monotonicity in $\sqrt t\le\beta L_m$, and \eqref{guard} applies. Elsewhere choose volatility $a$.

The operator $-\partial_t+\sigma^2\partial_{xx}/2$ vanishes on a selected term of \eqref{potential}. On each other term it is bounded above by
$C r_l^{p+1}t^{-p/2-1}\exp(-c|x-z|^2/t)$.
Use half the exponent outside the indicated interval to gain $(\sqrt t/L_l)^{p+3}$ by taking $A_0$ large, and sum the other half by spacing. The drift per level is at most
\[
 C r_l^{p+1}t^{-p/2-1}(\sqrt t/L_l)^{p+3}
 = C\lambda^{p+1}\sqrt t/L_l^2 .
\]
Since active levels have $L_l\ge\sqrt t/\beta$, the sum is at most $C\lambda^{p+1}/\sqrt t$.

Implement these choices on deterministic partitions containing all activation endpoints, freezing the choice at each left endpoint. For fixed $n$, periodicity and positive active times give uniform continuity of the derivatives used in the generator expansion. Its error is $o_n(h)$ on a step of length $h$, uniformly in position. Sum first over active levels and then telescope for each one. As the mesh tends to zero,
\[
 \sum_{l:\,s\ge r_l^2}\E |f_l(Z_s)|
 \le \sum_{l:\,s\ge r_l^2}\E W_l(t_l,Z_{s-t_l})+
 C\lambda^{p+1}\sqrt s+o_n(1).
\]
Use $W_l(s,x)$ for $t_l=s$ and the upper-end supremum otherwise. Add \eqref{short} for inactive levels. The negative of the resulting deterministic bound is a lower bound for $P_s f(x)$, since every partition uses a common control.

\begin{lem}\label{entrance}
The estimate $P_s f(x)\ge-C\lambda^{p+1}L_j$ holds in each of the following cases.
\[
 \begin{array}{ll}
 s=L_j^2,&d_j(x)\le L_j/4,\\
 r_j^2\le s\le L_j^2,&|d_j(x)-L_j/4|\le r_j/4 .
 \end{array}
\]
\end{lem}
\begin{proof}
For $l\ge j$ the first case uses only upper ends. In the second case, when $s<\beta^2 L_l^2$, one has $d_l(x)\ge c L_l$. This follows from the entrance position when $l=j$. For $l>j$, $x$ is within $r_j/4$ of $G_j$, and $r_j\le\sqrt s<\beta L_l$. The second condition in \eqref{guard} gives $d_l(x)\ge4L_l-r_j/4$. Thus \eqref{potentialbound} costs at most $C\lambda^{p+1}L_l$ per such level. The sum for $l\ge j$ is bounded as required.

For $l<j$ we have $s\le L_j^2<\beta^2 L_l^2$ if $B>1/\beta$, and
$d_l(x)\ge(K/2)(r_l+L_j\sqrt{1+\log(L_l/L_j)})$
by \eqref{guard}. In \eqref{short} for $s<r_l^2$ enlarge $r_l$ in the prefactor to $r_l^{p+1}s^{-p/2}$. Both this estimate and \eqref{potentialbound}, divided by $\lambda^{p+1}L_j$, are bounded by
\[
 C u^{p+1}v^{p/2}e^{-cK^2 v(1+\log u)}\le C u^{-2},
 \quad u=L_l/L_j,\quad v=L_j^2/s
\]
for $K$ large. Sum geometrically and include the integrated drift.
\end{proof}

\subsection{An entrance estimate for the discrete policy}
Let
\[
 A=H\lambda^{p+1},\quad g(z)=A\sum_{l=1}^N r_l\cos(z/r_l),\qquad
 U(s,z)=P_s(f+g)(z).
\]
Here $H$ is a large fixed constant. Since $NA\le H\eps^p\lambda\to0$, the final test will be $(f+g)/3$. For any centered displacement $Y$ of variance at most $b^2 s$,
\begin{equation}\label{perturb}
 |\E g(z+Y)-g(z)|\le CA\sum_l\min(r_l,s/r_l)\le CA\sqrt s,\qquad
 |U(s,z)-P_s f(z)-g(z)|\le CA\sqrt s .
\end{equation}
Use twice the amplitude or the second derivative, then split the geometric sums at $\sqrt s$. For symmetric displacements $\pm R$ the first bound is $CA R$.

Consider any sign policy for $U$ and set $I_j=n-r_j^2$. Then
\begin{equation}\label{avoid}
 \Prob(d_j(X_{I_j})\le r_j)\le C_H\lambda^p .
\end{equation}
Let $\tau$ be the first entrance into $d_j\le L_j/4$ between $n-L_j^2$ and $I_j$, inclusive, setting $\tau=I_j$ if no entrance occurs. Restrict to actual entrance with no jump exceeding $r_j/4$ from the start of this segment through entrance. This event is known at $\tau$. The desired event outside this restriction has probability at most $C L_j^2/r_j^3$ by the third moment bound. At entrance write $s=n-\tau$, $x=X_\tau$. Either this is the initial point or the overshoot is at most $r_j/4$, so Lemma~\ref{entrance}, \eqref{perturb} and the sign comparison \eqref{gain} give
\[
 \E_\tau(f+g)(X_n)\ge g(x)-C_H\lambda^{p+1}L_j-CJ.
\]
Conversely for $l>j$ use $s\ge r_l^2$, and for $l<j$ use $d_l(x)\ge2r_l$ by \eqref{guard}. Hence $\E_\tau f_l(X_n)\le P_s f_l(x)+CJ\le CJ$ for $l\ne j$ by \eqref{negative}. For $f_j$ condition at $I_j$ and use \eqref{negative} there. For $g$ use the centered future displacement in \eqref{perturb}. The upper bound is therefore
\[
 g(x)+CA L_j+CNJ-c r_j\Prob(d_j(X_{I_j})\le r_j\mid\cF_\tau).
\]
Compare and integrate, using $NJ/r_j+L_j^2/r_j^3=o(\lambda^p)$ uniformly. This proves \eqref{avoid}. Apply \eqref{trans} to $\ind_{\{d_j\le r_j/2\}}$ at radius $r_j/2$ and enlarged radius $(D_1+1)r_j$. For every fixed $D_1>0$,
\begin{equation}\label{avoidmore}
 \Prob(d_j(X_i)\le D_1r_j)\le C_{H,D_1}(\lambda^p+r_j^2/n)
 \qquad(I_j\le i\le n).
\end{equation}

\subsection{Geometry at the observation time}
For $1\le h<L/4$, integer $L\le\sqrt i$, and any translate of $L\Z$,
\begin{equation}\label{lattice}
 \Prob(\dist(X_i,z+L\Z)\le h)\le C\{(h/L)^\nu+h^{-\nu}\}
\end{equation}
for some $\nu>0$. Condition on the start of the last $L^2$ steps. By \eqref{upperhit}, each of $O(m+1)$ targets within $(m+1)L$ costs at most $u_0=C((h/L)^{a^2/b^2}+1/h)$, and the rest cost $C/m^2$ together. Take $m$ of order $\max(1,u_0^{-1/3})$.

At $I_j$ put $x=X_{I_j}$. With probability at least $1/2$ the following inequalities hold simultaneously.
\begin{equation}\label{geometry}
 \begin{aligned}
 d_l(x)&>2D_1 r_l &&(l<j),\\
 \dist(x,L_l\Z\cup G_l)&>2D_2 L_j\sqrt{1+\log(L_l/L_j)} &&(l<j),\\
 \dist(x,(L_j/2)\Z)&>2\eta L_j,\\
 \dist(x,L_l\Z)&>D_3r_j\sqrt{1+\log q_l} &&(l>j,\ q_l=L_l/r_j\ge Q_0).
 \end{aligned}
\end{equation}
Take $D_1,D_2\ge4K+40$. The first failure probability is bounded by $C_{H,D_1}(N\lambda^p+\lambda^2)$ using \eqref{avoidmore} for $I_j\ge I_l$. For the next two use \eqref{lattice}. Their total is bounded by
\[
 C\sum_{m\ge1}(D_2 B^{-m}\sqrt{1+m\log B})^\nu+C\eta^\nu+o(1).
\]
For large fixed $D_3$ choose $Q_0>1/\beta$ large. The last failure costs at most
\[
 C\sum_{l>j:\,q_l\ge Q_0}
   (D_3\sqrt{1+\log q_l}/q_l)^\nu+CN r_j^{-\nu}.
\]
The $q_l$ are geometrically separated by at least 2. All applications have $h<L/4$ for the choices just indicated and sufficiently large $B$ and small $\eta$. First choose the geometry constants and small $\eta$, then $B$ sufficiently large. After fixing $H$, take $\eps$ small since $N\lambda^p\le\eps^p$. Each failure probability can be made at most $1/8$ for large $n$.

\subsection{A negative curvature interval and a gain}
Take $0<c_1=c_2/2<c_2<1/4$ and require $B^{-2}\le c_1/2$. For $x$ satisfying \eqref{geometry},
\begin{equation}\label{tiny}
 -C_*\lambda^{p+1}r_j\le P_s f(z)\le0
 \quad\text{if } |z-x|\le10r_j,\quad c_1r_j^2/2\le s\le2c_2r_j^2.
\end{equation}
The first three conditions of \eqref{geometry} hold throughout this spatial interval with the factors 2 removed, for $B$ large and $\lambda$ small. For $l\le j$ we are outside distance $2r_l$, and for $l>j$ we have $s\ge r_l^2$. Thus \eqref{negative} proves the upper bound by subadditivity.

For the lower bound use the common control above. The integrated drift costs $C\lambda^{p+1}r_j$. The $j$th term of \eqref{short} costs $Cr_j e^{-c\eta^2/\lambda^2}$. For $l<j$ use both distance conditions, since the second concerns the entire coarse grid. The sum from \eqref{short} is at most
\[
 Cr_j\sum_{m\ge1} B^m
 \exp[-c(B^{2m}+\lambda^{-2}(1+m\log B))]\le Cr_j e^{-c'/\lambda^2}.
\]
For $l>j$ with $q_l<Q_0$, either use the upper end or \eqref{potentialbound} with $L_l/\sqrt s$ bounded. The cost per term is at most $C\lambda^{p+1} L_l$ and $\sum L_l\le2Q_0 r_j$ over these levels. For $q_l\ge Q_0$ the last condition of \eqref{geometry} gives $d_l(z)\ge(D_3/2)r_j\sqrt{1+\log q_l}$ if $D_3\ge20$. Here $s<\beta^2 L_l^2$, so \eqref{potentialbound} costs at most
\[
 C\lambda^{p+1} r_j q_l^{p+1}e^{-c D_3^2(1+\log q_l)}
 \le C\lambda^{p+1} r_j q_l^{-2}
\]
by fixing $D_3$ large enough. This proves \eqref{tiny} with $C_*$ independent of $H,\eps,n$.

Let $\ell$ be the sum of tangents at $x$ to the terms of $g$ with $l<j$. Their Taylor errors and the finer amplitudes together are bounded by $CA r_j/B$. By \eqref{perturb} and \eqref{tiny}, on the displayed cylinder
\[
 |U(s,z)-\ell(z)-A r_j\cos(z/r_j)|
 \le A r_j(C_*/H+C\sqrt{2c_2}+C/B).
\]
Take $c_2$ small, then $B$ large, then $H$ large, making the parenthesis less than $1/16$. The earlier probability requirements allow this order, with $\eps$ last. For any integer $k\in[c_1 r_j^2,c_2 r_j^2]$ and a nearest cosine peak $z_0\in2\pi r_j\Z$ to $x$,
\[
 U(k,z_0+r_j)+U(k,z_0-r_j)-2U(k,z_0)\le-cA r_j
\]
since $2(1-\cos1)>4/16$. The second difference integrates $U_{xx}$ against a triangular kernel of mass $r_j^2$. At some point within $r_j$ of $z_0$ we have $U_{xx}\le-cA/r_j$. Rescale the cylinder, subtract $\ell$ and divide by $A r_j$. Lemma~\ref{interior} makes this a strictly negative curvature interval of radius $d r_j$ within $6r_j$ of $x$, with $d>0$ uniform. One can select a smaller such interval measurably by a fixed finite grid relative to $x$.

For every $z$ in this interval a nearest $L_j$-grid point $y$ is retained. Indeed the first two distance bounds, each with factor 2 removed, give at least half the sum of their lower bounds for distance to $C_l$ before a shift of at most $L_j/2$. This verifies \eqref{guard} and keeps $z,y,2z-y$ beyond $8r_l$ from each coarser center. The half-grid condition gives
\[
 \eta L_j\le R=|z-y|\le L_j/2,\qquad
 \dist(2z-y,L_j\Z)\ge2\eta L_j .
\]
Thus $f(y)=\xi r_j$, while $|f(z)|+|f(2z-y)|\le2r_j/B$. Since $|P_k f-f|\le2b\sqrt k$, the choices of small $c_2$ and large $B$ can also ensure
\[
 \tfrac12(P_k f(y)+P_k f(2z-y))-P_k f(z)\ge c_3 r_j .
\]
Indeed the lower bound in units of $r_j$ is $\xi/2-3/(2B)-4b\sqrt{c_2}$, so take $c_3=\xi/4$. Replacing $P_k f$ by $U(k,\cdot)$ changes this difference by at most $CA(L_j+r_j)=O(H\lambda^p r_j)=o(r_j)$ by \eqref{perturb}.

For clarity, fix $\xi,D,C_0,A_0,\beta,K$ first, then $D_1,D_2,D_3,Q_0,\eta$. Choose $c_2$ small, $c_1=c_2/2$, then $B$ and $H$ large in order, then $\eps$ small, finally $n$ large. In choosing $D_3$ the exponential bound uses $s\le r_j^2$, with $c_1$ entering only the prefactor.

At each step in this window use \eqref{rare} if curvature is negative, the nearest retained center gives the displayed range of $R$, and the difference for $U$ is at least $c_3 r_j/2$. Else use a symmetric baseline sign step, also outside the disjoint windows. These are Borel choices with fixed tie breaking. All preceding estimates for sign policies apply to this very policy. Given a good $X_{I_j}$, there are $r_j^2-k-1\asymp r_j^2$ steps until the specified step begins. By \eqref{hit} its probability of using \eqref{rare} is bounded below, separately for each $k$. The curvature correction in \eqref{premium} is nonnegative. The contribution on selection is at least $c\gamma\omega(C\sqrt n)r_j/L_j^3$. Hence
\[
 T^n(f+g)(0)-U(n,0)\ge c\gamma\omega(C\sqrt n)N\lambda^3-C .
\]
The bounded loss includes all small components and time remainders by Section~\ref{regular}. Divide by $3\sqrt n$ and use $N\lambda^3\asymp J^{1-3/p}$. This finishes Theorems~\ref{main} and \ref{tails}.

\section{The zero lower endpoint}\label{stopping}
For $a=0<b$, divide increments by $b$, so variances range from 0 to 1 and $M=m_3/b^3\ge1$ bounds the absolute third moments. The closed family contains the zero step and a law $\mu_*$ of variance 1. Now
\[
 u(t,x)=P_t f(x)=\sup_{\tau\le t}\E f(x+B_\tau).
\]
Indeed the terminal quadratic variation $A_t$ of a controlled integral is a stopping time in the time-changed filtration. Extend the integral by Brownian increments if needed and use the inverse $C_s=\inf\{r:A_r>s\}$, so $\{A_t\le s\}=\{t\le C_s\}$. Enlargement preserving Brownian motion does not change the value by deterministic grid recursion and rounding. Conversely stop by switching the volatility to zero. We prove $|T^n f(0)-u(n,0)|\le CM$ for every bounded 1-Lipschitz $f$, with universal constants.

\subsection{The contact set}
Let $C_t=\{u(t,\cdot)>f\}$ and $F_t=\R\setminus C_t$. The continuation sets $C_t$ increase with $t$. Brownian scaling of stopping rules on $[0,1]$ gives
\begin{equation}\label{growth}
 0\le u(t+h,x)-u(t,x)\le\sqrt{t+h}-\sqrt t .
\end{equation}
The function is 1-Lipschitz in space. We will use, for $t>0$,
\begin{align}
 &q=u_t\ \text{continuous},\quad
 0\le q\le(2\sqrt t)^{-1},\qquad q=0\ \text{on }F_t,\label{contact}\\
 &u_{xx}\le2q\ \text{in spatial distributions},\qquad
 u_{xx}=2q\ \text{in }C_t,\label{obst}\\
 &|q(t,x)-q(s,y)|\le C r^{-2}(|x-y|+\sqrt{|t-s|})
 \quad(t,s\in[r^2/2,2r^2]).\label{qstop}
\end{align}
We give details since the spatial curvature can have a singular negative part.

Dynamic programming gives $u(t,x)\ge\E u(t-h,x+B_h)$ and the heat equation in the open continuation region. For the latter, rounding a stopping time up on a grid of mesh $\Delta$ costs at most $\sqrt\Delta$ by Brownian isometry. In a closed rectangle strictly in continuation, the grid value must continue for small mesh. Stop its martingale at exit. Grid exit times converge to the true exit by immediate crossing at a Brownian boundary hit. Bounded convergence gives the heat mean-value property on interior rectangles, hence interior smoothness and the equation (equivalently mollify locally first).

For $Q_h(t,x)=(u(t+h,x)-u(t,x))/h$ and $0\le d\le t$ one has
\begin{equation}\label{subm}
 0\le Q_h(t,x)\le\E Q_h(t-d,x+B_d).
\end{equation}
Compare the same stopping rule up to $d$, using the two continuation values on reaching $d$. Their difference is nonnegative so the survival indicator can be dropped before taking suprema. Pasting near-optimal rules on a countable partition is justified by spatial Lipschitz continuity. Thus $Q_h(t-d,x+B_d)$ is a continuous submartingale in $d$.

For $z\in F_T$, $Q_h(t,z)=0$ if $t+h\le T$. Stop at first contact with $z$ or at $t/2$ and use reflection and \eqref{growth} to get $Q_h(t,y)\le C|y-z|/t$ in this case. For $t\ge T>0$ and $h<T/4$ first go back to $T-h$ in \eqref{subm}. This gives
\[
 Q_h(t,y)\le (C/T)(|y-z|+\sqrt{t-T+h}).
\]
At $(T,z)$ the right derivative is zero and nesting gives the left derivative. These bounds give continuous extension of the interior derivative by zero. This proves \eqref{contact}. Test the dynamic inequality against a nonnegative smooth compactly supported function $\chi$, subtract $u(t-h)$ and divide by $h$. For the ordinary heat operator $K_h$, $(K_h\chi-\chi)/h\to\chi''/2$ in $L^1$. This proves \eqref{obst}.

Here is a local version of \eqref{qstop}. On a unit cylinder where $q\le L$, the spatial Lipschitz and time $1/2$-H\"older constants on a smaller cylinder, including its top, are at most $CL$. By passage to the limit in \eqref{subm}, $q$ is a submartingale along backward Brownian paths away from time zero. At a contact $(T,z)$ in the interior, stop on hitting $z$, exiting a fixed small interval, or after a fixed small time. The gambler's ruin probability and reflection give $q(T,y)\le CL|y-z|$. For later times go back to $T$, stopping also at a fixed lateral margin. Brownian maximal bounds then give $q(t,y)\le CL(|y-z|+\sqrt{t-T})$ locally.

Define
\[
 d(t,x)=d_0\wedge\inf_{0\le T\le t,\ z\in F_T}\max(|x-z|,\sqrt{t-T})
\]
with $d_0$ below the available margins. In the backward cylinder of radius $d/2$ at a continuation point, $q\le CLd$ by using a contact within $2d$ when $d<d_0$, and the direct bound otherwise. A contact later than the point being estimated can be moved back by nesting. Interior heat estimates give $|q_x|\le CL$ and $|q_t|\le CL/d$. Extend the spatial bound across contacts by zero. At fixed $x$,
$0\le d(t,x)-d(t-\Delta,x)\le\sqrt\Delta$
by moving any later contact back and reusing older candidates. If $d(t,x)>2\sqrt\Delta$, integrate the time derivative. Otherwise both endpoint values are at most $CL\sqrt\Delta$. This proves the local assertion. Rescaling and \eqref{contact} give \eqref{qstop}.

\subsection{Local costs}
Let $r\ge10$, $r^2\le s\le2r^2$, $H\ge4r^2$, $0<\eta\le1$. Use the condition
\begin{equation}\label{quiet}
 \sup_{|y-x|\le r}\{u(H+2r^2,y)-u(r^2/8,y)\}\le\eta r .
\end{equation}
If it holds set $A=\eta^{1/3}+r/\sqrt H$, else set $A=1$. Under \eqref{quiet}, $q\le C\eta^{1/3}/r$ in $[r^2/4,2r^2]\times[x-r,x+r]$. Indeed a value $rq=d$ persists at half height for a backward time $cd^2 r^2$ by \eqref{qstop}, and the time integral is bounded by $\eta r$. The local version gives \eqref{qstop} with an extra factor $\eta^{1/3}$ on $[r^2/2,2r^2]\times[x-r/2,x+r/2]$.

For a centered step $Y$ of variance $v\le1$ and third absolute moment at most $M$, write $\Delta=(1+v)/2$. Then
\begin{equation}\label{costup}
 \E u(s-\Delta,x+Y)-u(s,x)\le CM A/r^2 .
\end{equation}
Put $w=u(s-\Delta,\cdot)$ and $q_0=q(s-\Delta,x)$. Take a supergradient $p_0$ at $x$ in the semiconcave sense, $|p_0|\le1$. For $|y|\le r/2$ integrate \eqref{obst} in either direction to obtain
\[
 w(x+y)\le w(x)+p_0 y+q_0 y^2+C A|y|^3/r^2 .
\]
If \eqref{quiet} fails use the Lipschitz bound for larger jumps. Otherwise $W=u(H+2r^2,\cdot)$ satisfies $W''\le C/\sqrt H$ and $0\le W-w\le\eta r$ in the specified interval. In direction $\delta=\sgn(y)$ the secant slope of $W$ at distance $r/4$ is at most $\delta p_0+CA$ by the last display. Extend using concavity of $W(x+\delta h)-Ch^2/(2\sqrt H)$ on $h\ge0$. Thus for $|y|>r/2$,
\[
 w(x+y)-w(x)-p_0y\le C(\eta r+A|y|+y^2/\sqrt H)\le CA|y|^3/r^2.
\]
Now $vq_0\le\Delta q_0$ and the error in the time integral is $O(A/r^2)$, giving \eqref{costup}. All coarse estimates also hold by taking $A=1$ unconditionally.

For $Y\sim\mu_*$, $x\in C_{s-1}$, the other direction is
\begin{equation}\label{costdown}
 u(s,x)-\E u(s-1,x+Y)
 \le CM A/r^2+2\E[|Y|\ind_{\{[x,x+Y]\cap F_{s-1}\ne\varnothing\}}],
\end{equation}
where the segment is unoriented. For small steps missing contact use equality in \eqref{obst}. For any large step $q_0 y^2\le CA|y|^3/r^2$, and on a segment without contact the tangent is a lower bound by convexity. On crossing, use Lipschitz continuity at cost $2|y|$. For a small crossing the quadratic loss is again covered since $q=0$ at contact and $q_0\le CA |y|/r^2$. At $x\in F_{s-1}$ one can stop, losing at most $C/r^2$ by \eqref{qstop}.

\subsection{Summing the costs}
Start at $s_0=T>0$, $X_0=x_0$. Use centered conditional steps with variances $v_i\le1$, conditional absolute third moments bounded by $M$, and $s_{i+1}=s_i-(1+v_i)/2$. Stop at $\nu\le\min(n,\lfloor T\rfloor)$. Suppose for every stopping time $\theta\le\nu$ and $L>0$ that
\begin{equation}\label{prefix}
 \E[u(s_\theta+L,X_\theta)-u(s_\theta,X_\theta)]\le L/\sqrt T+K .
\end{equation}
We show, with $s_*=\max(128^2,2M^2)$, that the choices $A_i$ below satisfy
\begin{equation}\label{sumcost}
 \E\sum_{i<\nu:\,s_i\ge s_*} M A_i/s_i\le CM(1+\log(1+K/M)).
\end{equation}
Use bands $r^2\le s_i<2r^2$ for dyadic $r^2$. There are at most $2r^2+2$ steps per band. Write
\[
 \rho=r/\sqrt T,\qquad H=4r^2\rho^{-1/2},\qquad
 e=\sqrt\rho+(M+K)/r,\qquad \eta=e^{1/5}.
\]
For $e$ exceeding a fixed small threshold take $A_i=1$. Since $r\ge M$ on the bands in question, their count is at most $C(1+\log(1+K/M))$. On the others use \eqref{quiet}. Steps satisfying it cost per band at most $CM(e^{1/15}+\rho^{1/4})$, summable geometrically.

Let $L=H+2r^2$. Write $E_r$ for the event that at some $j\le\nu$ the increment $u(s_j+L,X_j)-u(s_j,X_j)$ exceeds $\eta r/2$. Apply \eqref{prefix} at first exceedance, using $\nu$ if there is none. By nonnegativity,
$\Prob(E_r)\le Ce/\eta$.

If step $i<\nu$ fails \eqref{quiet}, select a witness $y$ within $r$ of $X_i$ by a countable dense set. Given $\cF_i$, the union of the following three events has probability at least a universal $c>0$.
\begin{equation}\label{probe}
 E_r,\qquad \nu-i<m,\qquad
 \sum_{h=i}^{((i+m)\wedge\nu)-1}(1-v_h)\ge\gamma s_i,\qquad
 m=\lfloor0.97s_i\rfloor ,
\end{equation}
where $\gamma>0$ is a small fixed number.

To see this, extend the process past stopping by independent standard normals and supplement each step with an independent random sign times $\sqrt{1-v_h}$, bringing its conditional variance to 1. Let $Z_l$ denote the resulting displacement in $l$ steps from $i$, and put $m_1=\lfloor0.95s_i\rfloor$. Then
\[
 \Prob(Z_{m_1}<-2r,\ Z_m>2r\mid\cF_i)\ge c_1>0 .
\]
Test $(Z_{m_1},Z_m)/r$ by a nonzero smooth function between zero and one supported inside the indicated scaled region. Replace the steps by Gaussians from last to first. Their deterministic vector multipliers are $(\ind_{\{l\le m_1\}},1)/r$, and convolution with future Gaussians preserves the derivative bounds. Matching conditional means and covariances leaves error $CmM/r^3\le CM/r$. The Gaussian covariance has bounded trace and determinant $m_1(m-m_1)/r^4$ bounded below. Thus a sufficiently small threshold for $e$ suffices.

Stop the auxiliary noise before its next conditional variance would bring the cumulative sum above $\gamma s_i$. Its maximum absolute displacement exceeds $r/2$ with probability at most $C\gamma$. The chance of an original jump over $\eta r/4$ in these steps is at most $CM/(\eta^3 r)\le C e^{2/5}$. Choose $\gamma$ small, then the threshold small. Outside the last two events of \eqref{probe}, the noise truncation has no effect. On the remaining positive-probability crossing, an original grid point $X_j$ between the two observations is within $\eta r/4$ of $y$, with
\[
 s_j\le0.05s_i+1+\gamma s_i/2\le r^2/8 .
\]
Lipschitz continuity twice and time monotonicity then give $E_r$.

For the second event in \eqref{probe}, $s_\nu\ge0.03s_i$. For the third, $\sum_{h<\nu}(1-v_h)=2(s_\nu-T+\nu)\le2s_\nu$. Thus either requires $c_\gamma r^2\le s_\nu\le2r^2$, possible on only a bounded number of bands on each path. Multiply the conditional union bound by the predictable failure indicator divided by $s_i$, take expectations and sum. Since $\sum 1/s_i\le4$ on each band the result is bounded by $C+C\sum_r e^{4/5}\le C$ over the remaining bands. This proves \eqref{sumcost}.

\subsection{Closing the two estimates}
For fixed $n,M,f$, let $B_0$ be the supremum of
$D_\nu=\E u(s_\nu,X_\nu)-u(T,x_0)$ over all such processes, starting points, horizons and stopping times, without assuming \eqref{prefix}. Allow deterministic step caps $N\le\min(n,\lfloor T\rfloor)$ and standard Borel histories. The trivial zero horizon gives zero and requires no use of \eqref{prefix}. By time monotonicity and isometry $0\le B_0\le\sqrt n$. Conditional on a stopped history at $\theta\le\nu$, the remaining cap $N-\theta\le s_\theta$ is admissible, so $D_\nu-D_\theta\le B_0$. For processes with $D_\nu\ge0$, $D_\theta\ge-B_0$. Keeping the same path and rule but increasing $T$ by $L$ gives prefix gain at most $B_0$. Subtraction and \eqref{growth} prove \eqref{prefix} with $K=2B_0$.

After first reaching $s_i<s_*$ bound the whole remaining net gain by $CM$ in expectation using isometry, at most $2s_*+1$ further steps, and \eqref{growth}. By \eqref{costup} and \eqref{sumcost},
\[
 B_0\le CM(1+\log(1+2B_0/M)),\qquad B_0\le CM .
\]
At $T=n=\nu$, $u(s_n,X_n)\ge f(X_n)$, which proves the upper comparison.

For the reverse comparison take independent $\mu_*$ steps and $s_i=n-i$. Stop if $s_i<s_*$ or $X_i\in F_{s_i-1}$, checking the small horizon first. Otherwise take one step and stop at the new point if the segment meets $F_{s_i-1}$. Thereafter use the zero step. Denote the stopping index by $\nu$. The terminal gap $u(s_\nu,X_\nu)-f(X_\nu)$ is at most $CM$, except at a crossing where it is at most twice the crossing length.

Write $d_i=\dist(X_i,F_{s_i-1})$ before a step, with infinite distance to the empty set. Resolve ties for a nearest point to the left. For $D\ge C_1 M$,
\[
 \E\sum_{i<\nu}\ind_{\{d_i\le D\}}\le C D^2.
\]
From the first eligible step, there is probability bounded below to move by at least $D$ toward a nearest contact within $\lceil4D^2\rceil$ steps of the extended independent sequence. This follows by the preceding smooth Gaussian replacement in one dimension. The contact persists as time remaining decreases, so either the process has already stopped or it crosses. Skip the block and restart at the next eligible step. The number of blocks has a geometric tail. The crossing length is therefore bounded in expectation by
\[
 D_0+C\sum_{D=2^jD_0,\ j\ge0}D^2\E_{\mu_*}[|Y|\ind_{\{D\le|Y|<2D\}}]\le CM,\qquad D_0=C_1 M .
\]
Indeed a crossing in such a block of lengths requires $d_i\le2D$, and the next law is always the same $\mu_*$.

Let $J_0$ be the expected sum before $\nu$ of the positive parts of $u(s_i,X_i)-\E_i u(s_{i+1},X_{i+1})$. It is finite. Each expected prefix loss is at most $J_0$, while the extended-horizon prefix gain is at most $B_0$. Thus \eqref{prefix} holds with $K=J_0+B_0$. All steps before $\nu$ have $s_i\ge s_*$. Applying \eqref{costdown}, \eqref{sumcost} and the crossing bound gives
\[
 J_0\le CM(1+\log(1+(J_0+B_0)/M))\le CM(1+\log(1+J_0/M))
\]
after enlarging the constant. Hence $J_0\le CM$, and adding the terminal gap proves the lower comparison. Returning to the original units gives $C m_3/(b^2\sqrt n)$.

\subsection{Varying the upper endpoint}
If $m_q\le1$, take the minimum of this bound and $2b$. For $q=4$ use also $m_3\le b\sqrt{m_4}$. Optimizing yields the upper orders in Theorem~\ref{degthm}. For a fixed bounded payoff $\varphi(x)=\min(|x|,1)$ take the zero law and a law with masses $c/(2n)$ at each of $\pm n^{1/q}$ and the remaining mass at zero, $c=1/4$. Write $d_n=n^{1/q-1/2}$. Then $m_q=c$, $b=\sqrt c\,d_n$. The normalized discrete payoff has expectation at most $c d_n$ under every policy by the triangle inequality. Constant full volatility gives $(\sqrt{2c/\pi}+o(1))d_n$, strictly larger in leading order. This also works without the zero law for the corresponding single-law comparison.

This modifies the example on the last page of \cite{Krylov}. With probabilities $n^{-1/2}$ at each of $\pm1$ as there, the sum of $n$ independent steps scaled by $n^{-1/4}$ has variance 2 and infinitesimal bounded summands. The triangular array central limit theorem and uniform integrability give convergence of the first absolute moment to that of $N(0,2)$.

\subsection{A separate embedding check}
For completeness, the varying-endpoint upper bound also follows by embedding, as in the approach to stopping in \cite{LR,BDGtree}. Work in the original spatial units and use Brownian horizon $nb^2$. For a centered law $\mu$ let $\mu_+,\mu_-$ be the measures of the positive and negative magnitudes off zero, with common first moment $c$. With the zero mass take time zero. For the rest, sample $(l,r)$ with measure $(l+r)\mu_-(dl)\mu_+(dr)/c$ and run Brownian motion to first exit from $(-l,r)$. For $c=0$ take only time zero. The measure has mass $1-\mu(\{0\})$, and the exit probabilities $r/(l+r),l/(l+r)$ give exactly $\mu$. The kernel is measurable in $\mu$.

Generate the intervals with fresh independent randomness at each step. Conditional on the history before the draw, the duration $\xi_i$ has mean equal to the step variance and $\E_i\xi_i^{q/2}\le C_q\E_i|Y_i|^q$ for $q=3,4$. This follows from Brownian isometry and the Burkholder--Davis--Gundy and Doob inequalities on each fixed bounded interval, followed by mixing. Write $\tau_k=\sum_{i<k}\xi_i$ and $A_k=\sum_{i<k}\E_i\xi_i$. The martingale moment inequality for $1<q/2\le2$ and the maximum bound give
\[
 \E|\tau_n-A_n|+\E\max_{i<n}\xi_i\le C_q(n m_q)^{2/q}.
\]
For an arbitrary policy $A_n\le nb^2$, so cap $\tau_n$ at $nb^2$. Conversely use independent full-variance steps, so $A_n=nb^2$. For any Brownian stopping time $\rho\le nb^2$ take the first $k$ with $\tau_k\ge\rho$, capped at $n$. This is a stopping index for the histories through the completed embeddings. The extra history leaves the next law unchanged, so its reward is bounded by the discrete value. The time discrepancy is at most $\max_i\xi_i+|\tau_n-nb^2|$. In each direction Brownian isometry between the two stopping times and Lipschitz continuity give $D_n\le C_q m_q^{1/q} n^{1/q-1/2}$.

\section{Half-lines}\label{half}
Let $K_n$ be the supremum over half-lines of the absolute difference of the upper probabilities for the normalized walk and the continuous control at time 1. Use the compact family of Section~\ref{rep} and measurable policies. Thresholds correspond to starting points on the unnormalized scale. Reflection covers either orientation.

\begin{thm}\label{kol}
Fix both endpoints $0\le a\le b$ with $b>0$ and a budget $M\ge b^3$. Over families with these endpoints and $m_3\le M$, the supremum of $K_n$ is of order $J/\sqrt n$ if $a>0$ except at $a=b,\ M=b^3$, and of order $1/\sqrt n$ in that exception and for $a=0$. The constants may depend on $a,b,M$. Each lower bound uses a fixed finite family of finitely supported laws.
\end{thm}

\subsection{Positive lower variance}
Consider the payoff $\ind_{\{x\ge0\}}$. Put $\sigma(x)=a$ for $x\ge0$, $b$ otherwise. The formula of Peng and Zhou \cite[Theorem 2 and Corollary 1]{PZ} is
\[
 F_s(x)=F(x/\sqrt s),\qquad
 F(z)=\frac{\sqrt{2/\pi}}{a+b}\int_{-\infty}^z
 e^{-y^2/(2\sigma(y)^2)}\,dy .
\]
Indeed $F$ is $C^2$ and $G(F'')=-zF'/2$. Sandwich the payoff with $F_\eps(x\pm\delta)$ adjusted by their tail errors, then let $\eps\downarrow0$ and $\delta\downarrow0$ in this order.

\begin{rem}[Why the lower endpoint is fixed]
Take $b=M=1$ and let $a=c n^{-1/5}$, $0<c\le1/2$. In addition to the symmetric unit step allow the law
\[
 (1-a^6)\delta_0+\tfrac12a^6(\delta_{-a^{-2}}+\delta_{a^{-2}}).
\]
It has variance $a^2$ and third absolute moment 1. For the closed right half-line from zero, using the low law at all times gives probability at least $(1-a^6)^n$. The continuous value is $F(0)=1/(1+a)$. Thus
\[
 K_n\ge a/(1+a)-na^6\ge(1/2-c^5)a .
\]
This rules out a constant uniform as positive $a$ tends to zero. At $a=0$ the availability of a zero step changes the comparison.
\end{rem}

Take $h(z)=(1+z^2)^{-1}$, $H_s(x)=s^{-1/2}h(x/\sqrt s)$. For a step of variance $v$, $s\ge1$, $z=x/\sqrt s$,
\begin{align*}
 \E F_s(x+Y)-F_{s+1}(x)&=(v-\sigma(z)^2)F_s''(x)/2+O(s^{-3/2}h(z)),\\
 H_{s+1}(x)-\E H_s(x+Y)&=\tfrac12 s^{-3/2}(-h-zh'-v h'')(z)+O(s^{-2}h(z)).
\end{align*}
On $|z|\le2$ use Lipschitz continuity of $F''$ even at zero. For $|z|>2$ the derivatives decay along $|Y|\le|x|/2$. On the complement use $\E[|Y|^j\ind_{\{|Y|>|x|/2\}}]\le M(2/|x|)^{3-j}$ for $0\le j\le2$ on the bounded values and Taylor terms. Time remainders follow by differentiation in $s$.

The first leading term is nonpositive and vanishes with the corresponding endpoint. Outside a fixed compact interval, $-h-zh'-v h''\ge c h$ uniformly in $v$. Inside, $F'$ is bounded below. Put
\[
 W_s^\pm(x)=F_s(x\pm d_s)\pm A H_s(x\pm d_s),\qquad
 d_{s+1}-d_s=B/s.
\]
Choose $A$ large to cover the exterior errors, then $B$ large for the interior by the shift contribution of order $B s^{-3/2}F'$. The shift of $H_{s+1}$ costs at most $CABs^{-2}h$ at the shifted scaled point. Thus for large $s_0$ and $s\ge s_0$,
$T W_s^+\le W_{s+1}^+$ and $T W_s^-\ge W_{s+1}^-$,
using an endpoint at the shifted point in the latter. Taking $d_{s_0}$ large gives an initial sandwich by Gaussian decay relative to $h$. Iteration costs $O(J/\sqrt n)$ for the shift and $O(s_0/n)$ for time, proving the upper bound.

\subsection{A logarithmic lower bound using skewness only on one side}
Except in the equality case, take the finite family from Section~\ref{waves}, now choosing $D>1$ for the third moment bound. From zero always take variance $\sigma(x)^2$, and put $D_0\ge1$ above the maximum jump. Write $g_s=F_s'$ and let $X_m$ follow any such policy. For $s\ge1$,
\begin{equation}\label{density}
 |\E_x g_s(x+Y)-g_{s+1}(x)|
 \le C s^{-2}e^{-c x^2/s}+C s^{-3/2}\ind_{\{|x|\le D_0\}}.
\end{equation}
Away from the interface band use the heat equation on the corresponding side and bounded jumps. In the band use $\Lip(g_s')+\norm{\partial_s g_s}_\infty\le Cs^{-3/2}$.

For an arbitrary starting position the expected number of visits to $[-D_0,D_0]$ in $l\ge1$ steps is at most
\begin{equation}\label{occupation}
 C\sqrt l\, e^{-c x^2/l}.
\end{equation}
Use a convex function equal to the square on $[-2D_0,2D_0]$ and extended by its tangent lines. Its expected increment is at least $a^2$ in the band and nonnegative elsewhere. Its Lipschitz bound gives total increase $C\sqrt l$. Stop first at entry and use the Azuma maximal bound for the probability of entry.

For paths from zero let $K$ be the least constant in
$\Prob(|X_m|\le R)\le KR/\sqrt{m+1}$
for $m\le n$, all these policies and $R\ge R_0\ge D_0$. It is finite for fixed $n$. Summing over annuli gives $\E e^{-cX_j^2/s}\le CK\sqrt s/\sqrt{j+1}$ for $s\ge R_0^2$. Telescope \eqref{density} with $s=t+m-1-j$ where $t\ge R_0^2$. Group $s\in[S,2S)$ with $S=2^h t$, $h\ge0$. If $S\le(t+m)/4$, the first index $j_0$ satisfies $j_0+1\ge c(t+m)$. By \eqref{occupation} and the annular estimate at $j_0$, the expected band visits in this block are at most $CKS/\sqrt{t+m}$. Both terms of \eqref{density} then cost at most $CK/\sqrt{S(t+m)}$ in total. Larger blocks cost $C/S$ by the supremum and \eqref{occupation}. Geometric summation gives
\begin{equation}\label{densityapprox}
 |\E g_t(X_m)-g_{t+m}(0)|\le C(1+K)/\sqrt{t(t+m)} .
\end{equation}
Take $t=R^2$, using $g_t\ge c/R$ on $[-R,R]$. Hence $K\le C+C(1+K)/R_0$, uniformly bounded after choosing $R_0$ large.

Choose $d>0$ small enough for $|F_k'''(x)|\ge c k^{-3/2}$ on $0<x\le d\sqrt k$. For $k_0\le k\le n/4$, $m=n-k-1$, use \eqref{densityapprox} at $m-k$ with $t=\delta k$. The expectation is at least $c/\sqrt n$ for large $k_0$ and the part outside $[-d\sqrt k,d\sqrt k]$ is at most $Ce^{-c d^2/\delta}/\sqrt n$ by the annular bound. Take $\delta$ small and then $k_0$ large. Since $\norm{g_t}_\infty\le C/\sqrt{\delta k}$, the probability of this interval is at least $c\sqrt{k/n}$. Use \eqref{hit} over $k$ more steps to obtain
\[
 \Prob(d\sqrt k/2\le X_m\le3d\sqrt k/4)\ge c\sqrt{k/n}.
\]
Increase $k_0$ so that this interval lies above $D_0$.

At $x>D_0$, $k\ge1$, choose the reflection of the low-variance skew law making the cubic contribution positive or zero. At $x<-D_0$ take the symmetric high-variance law. In the interface band use any available sign with the prescribed variance, and use the symmetric baseline on the last step. This avoids assigning a third derivative at zero. Outside the band the expansion of $\E_x F_k(x+Y)-F_{k+1}(x)$ has cubic term $\E_x[Y^3]F_k'''(x)/6$ and remainder at most $C k^{-2}e^{-c x^2/k}$. In the band loss is at most $C k^{-3/2}$ by Lipschitz continuity of $F_k''$. For $k\le n/3$ the expected loss from both remainders is at most $C/(\sqrt n\,k^{3/2})$ by the small-ball bound, replacing $k$ in the exponential by $\max(k,R_0^2)$. For larger $k$ sum the direct bounds. At $k=0$ the absolute error is bounded by $Ce^{-cx^2}$, again of expectation $O(n^{-1/2})$. The positive contributions total at least $c\sum_{k=k_0}^{\lfloor n/4\rfloor}1/(k\sqrt n)$, giving the claim. For $a=b,\ M=b^3$ use the classical Berry--Esseen bound and an atom of the symmetric walk nearest zero. By Stirling's formula that jump has size comparable to $1/\sqrt n$, forcing a distance at least half its size from a continuous distribution function.

\subsection{A barrier at the zero lower endpoint}
Scale to $b=1$, now writing $M$ for the rescaled bound $M/b^3$. Let $d$ denote signed distance, with target $d\le0$. By Brownian reflection the continuous value at time $s$ is $F(d_+/\sqrt s)$, where $F(z)=2\Phi_0(-z)$ and $\Phi_0,\phi_0$ denote the standard normal distribution function and density. Keep this smooth definition on the entire line. For $z\ge0$ let
\[
 h(z)=e^{-z^2/2}\int_0^z e^{w^2/2}(1+w)^{-1}\,dw .
\]
Then $h'+zh=1/(1+z)$, so $-h-zh'-h''=(1+z)^{-2}$ and $h''(0)=-1$. Also $h\sim z^{-2}$, $h^{(j)}=O(z^{-2-j})$ for $j=1,2,3$, and $h'$ is eventually negative. Indeed split at $z/2$ and put $w=z-v/z$ on the upper piece. The integrand becomes
$e^{-v+v^2/(2z^2)}/[z(1+z-v/z)]$ on $[0,z^2/2]$. Differentiation up to order three is dominated for $z\ge1$ by $C_j z^{-2-j}$ times a polynomial in $v$ times $e^{-3v/4}$, with exponentially small boundary terms. In particular $z^3 h'\to-2$.

Extend $h$ to negative arguments with bounded $C^3$ norm and zero far to the left. Set
$U_s(y)=F(y/\sqrt s)+A s^{-1/2}h(y/\sqrt s)$.
For fixed $A$ and large $s_0$, $s\ge s_0$, this decreases for $y\ge0$, is 1 at zero and at least 1 to the left. For $z=y/\sqrt s\ge0$,
\begin{equation}\label{heatbar}
 \partial_s U_s-\tfrac12 U_s''=\frac{A(1+z)^{-2}}{2s^{3/2}},\qquad
 \partial_s U_s=\frac{z\phi_0(z)}s-\frac{A(h+zh')}{2s^{3/2}} .
\end{equation}
Use the convex $C^1$ function
\[
 p_0(d)=
 \begin{cases}
 0&d\le0,\\
 d^2/(2D)&0<d<D,\\
 d-D/2&d\ge D .
 \end{cases}
\]
We claim $W_s(d)=U_s(p_0(d))$ satisfies $TW_s\le W_{s+1}$. For $d\le0$ this is immediate. Else put $y=p_0(d)$, $\lambda=p_0'(d)$. Convexity and the extension give $W_s(d+Y)\le U_s(y+\lambda Y)$ also when the tangent is negative.

For $y\ge D/8$, $D\ge CA$,
\[
 \partial_s U_s-\tfrac12 v\lambda^2 U_s''\ge c A s^{-3/2}(1+z)^{-2}.
\]
Check $v\lambda^2=1$ by \eqref{heatbar}. At zero effective variance, for large $z$ use $-(h+zh')\ge c(1+z)^{-2}$, and on the remaining compact set use $z\sqrt s\,\phi_0(z)\ge c y$. Interpolate. The spatial Taylor error in expectation is bounded by $CM(1+A/\sqrt s)s^{-3/2}(1+z)^{-2}$ by splitting the tail as in the positive lower variance case. The time error is at most $C(1+A/\sqrt s)s^{-2}(1+z)^{-2}$. Choose $A$ large first and then $D,s_0$ sufficiently large.
For $0<y<D/8$ we have $\lambda^2=2y/D<1/4$. Increase $s_0$ so $h''(z)<0$ in this range. By \eqref{heatbar}, $h+zh'=O(z)$ near zero and $1-v\lambda^2\ge3/4$, so the difference of generators is at least $cys^{-3/2}$. Time error is $O(ys^{-5/2})$ and space error $O(M\lambda^3s^{-3/2})$, absorbed since $\lambda^3\le2y/D$ and we can require $D\ge CM$. This proves the claim. The initial barrier dominates the payoff. Iteration and $0\le d_+-p_0(d)\le D/2$ give the desired upper error $C/\sqrt n$.

\subsection{The reverse bound and events}
Use independent full-variance steps with law $\mu_*$ in distance coordinates (reflect the original law if the orientation is reversed) and stop at the first $\nu$ with $D_\nu\le0$, $D_j=d+\sum_{i=1}^j Y_i$, $d>0$. We need
\begin{equation}\label{survive}
 \Prob_d(\nu>j)\le C(1+d)/\sqrt{j+1},\qquad
 \Prob_d(\nu>j,\ D_j\in[l,l+1])\le C(l+2)/(j+1)
\end{equation}
for nonnegative integers $l$. The crossing length argument in Section~\ref{stopping} applies to a fixed boundary, so $\E_d[|Y_\nu|\ind_{\{\nu\le j\}}]\le C$. Optional stopping gives $\E_d[D_j\ind_{\{\nu>j\}}]\le d+C$. Split at $\delta\sqrt j$ and, for the lower part, apply the independent last-half Berry--Esseen interval bound to get
\[
 \Prob_d(\nu>j)\le\frac{d+C}{\delta\sqrt j}
 +C(\delta+j^{-1/2})\Prob_d(\nu>\lfloor j/2\rfloor).
\]
Choose $\delta$ small and induct from large fixed $j$. This holds for reflected steps too. For the second inequality read the last half backwards. On survival with terminal value at most $l+1$, all reversed partial sums are below $l+1$, an event of probability at most $C(l+2)/\sqrt{j+1}$ by the first inequality for the reflected walk. Given this half the first half must end in a unit interval, at cost $C/\sqrt{j+1}$.

For $k\ge1$ expand the smooth extension $F(x/\sqrt k)$ at $x>0$ with a full-variance step. Splitting at $|Y|=x/2$ for $x>2\sqrt k$, now retaining the cubic tail decay, gives
\[
 |\E F((x+Y)/\sqrt k)-F(x/\sqrt{k+1})|
 \le C k^{-3/2}(1+x/\sqrt k)^{-3}.
\]
Capping at 1 on crossing costs an additional $C\E[|Y|\ind_{\{Y\le-x\}}]/\sqrt k$. Telescope at $j=n-k-1$ on surviving paths. For $j<n/2$ sum the direct bound and charge the single crossing by its expected length. For $j\ge n/2$ use \eqref{survive} and
\[
 \sum_{l\ge0}(l+2)(1+l/\sqrt k)^{-3}\le Ck,\qquad
 \sum_{l\ge0}(l+2)\E[|Y|\ind_{\{|Y|\ge l\}}]\le C(1+M).
\]
This costs $C/(n\sqrt k)$ per step. On the final step use \eqref{survive} and the Gaussian tail of $F(x)$ to bound the possible loss. The total is $O(n^{-1/2})$. For zero and symmetric unit steps the discrete capacity is constant between adjacent grid thresholds, while the normalized continuous capacity has derivative bounded away from zero on a fixed positive interval. This gives the matching lower bound and finishes the proof of Theorem~\ref{kol}.

Both open and closed half-lines have the same continuous values by threshold approximation, including the stopping problem started at the boundary. For an event already in the abstract space, bracket its indicator by bounded Lipschitz ramps of width $\delta$. For a left half-line with threshold $z$ this bounds its upper expectation between the policy capacities at $z-\delta$ and $z+\delta$. Send $\delta$ to zero by continuity of the continuous capacity for $b>0$. The argument uses no continuity of the discrete distribution and applies equally to policy capacities of the original family before closure. At a fixed threshold closure alone can change a capacity. For example the symmetric laws on $\{\pm(1-1/m)\}$, $m\ge2$, give one-step upper probability zero to $[1,\infty)$, whereas their closure gives $1/2$.

For $b=0$, both probability-law capacities are point masses at zero. Abstract event expectations need care. On $(0,1]$ take all bounded functions with a finite right limit at zero, and expectation equal to that limit. Put $X_i(\omega)=\omega$. All continuous finite-dimensional tests evaluate at the origin, giving Peng independence and zero moments. Yet $\ind_{\{n^{-1/2}\sum_i X_i\le0\}}$ is identically zero, with error 1. Under continuity from above this cannot happen. Write $S=n^{-1/2}\sum_i X_i$. A half-line at positive distance from zero is dominated by a bounded Lipschitz ramp vanishing at zero. For the two open half-lines with endpoint zero use $1\wedge m(\pm S)^+$ from below. Each ramp has upper expectation zero, and the residual decreases to zero. Use the complement for half-lines containing zero.

\section{Uniformly elliptic covariance sets}\label{multi}
Let $\mathcal A,\mathcal B$ be nonempty families of centered laws on $\R^d$ with $\E |Y|^3\le M$ and the same closed convex hull $\Gamma$ of covariance matrices. Assume $\lambda I\le Q\le\Lambda I$ for $Q\in\Gamma$, $\lambda>0$. Write $A,B$ for their step operators and $F(H)=\sup_{Q\in\Gamma}\tr(QH)/2$. Use the compact convex families of Section~\ref{rep}, so every covariance in $\Gamma$ is realized. Maximizing laws and inverse images of covariances admit Borel selections by compactness and the closed graph property.

\begin{prop}\label{block}
Fix $r\ge2$ and an integer $0\le N\le r^2$. For bounded Lipschitz $g$ with gradient of Lipschitz constant at most $C_0/r$,
\[
 \norm{A^N g-B^N g}_\infty\le C(1+\log r).
\]
The constant depends only on $d,\lambda,\Lambda,M,C_0$.
\end{prop}

\begin{cor}\label{higher}
For $\mathcal A$ define $D_n^{(d)}$ by \eqref{metric} with $T=A$, Euclidean Lipschitz constant and the semigroup for $u_t=F(D^2u)$. Then
$D_n^{(d)}\le C(d,\lambda,\Lambda,M)J^2/\sqrt n$.
\end{cor}
\begin{proof}[Deduction from Proposition~\ref{block}]
Use $B=P_1$ with the laws of unit-time controlled Brownian integrals of instantaneous covariance in $\Gamma$ \cite[Proposition 48]{DHP}. Isometry, constant controls and the Burkholder--Davis--Gundy inequality give the required covariance set and a common third-moment bound $M'=\max(M,C_d\Lambda^{3/2})$. Indeed $\E\int_0^1\sigma_s\sigma_s^\top ds\in\Gamma$ by convexity, and constant controls attain every element of $\Gamma$. The parabolic interior estimate \cite[Theorem 2.3]{Goffi} applied to the negated solution gives $\norm{D^2P_k f}_\infty\le C/\sqrt k$ for 1-Lipschitz data by subtracting a constant and scaling space by $\sqrt k$ and time by $k$. Compare one step by first moments. Then compare $A^{n-k}P_k f$ and $A^{n-k-h}P_{k+h} f$ with $k=1,2,4,\ldots<n$, $h=\min(k,n-k)$, using the proposition at $r=\max(2,\sqrt k)$ and contraction. Sum and divide by $\sqrt n$. Products of the positive-lower-variance examples with independent standard normal coordinates preserve the lower bounds for tests of the first coordinate. These examples have $\Gamma=\{\operatorname{diag}(s,I_{d-1}):a^2\le s\le b^2\}$ with an adjusted moment budget. They leave a gap in the multidimensional logarithmic power.
\end{proof}

\subsection{Quadratic approximation}
We prove the proposition in one direction, bounding $B^N g-A^N g$. Set $v_i=A^{N-i}g$, $0\le i\le N$. Then
\begin{equation}\label{semi}
 \norm{v_i-v_{i+1}}_\infty\le C/r,\qquad D^2v_i\ge-C_0 I/r .
\end{equation}
The first bound follows by contraction from $Ag-g$, and the second by preservation of semiconvexity under suprema. Use any $p_x\in\partial(v_i+C_0|\cdot|^2/(2r))(x)-C_0x/r$, where the first subdifferential is convex. We have
\begin{equation}\label{quad}
 |v_i(x+y)-v_i(x)-p_x\cdot y|\le C(1+|y|^2)/r,\qquad
 |p_y-p_x|\le C(1+|y-x|)/r .
\end{equation}
Indeed
$h(y)=v_i(x+y)-v_i(x)-p_x\cdot y+C_0 |y|^2/(2r)$
is nonnegative convex and $\E_\mu h(Y)\le C/r$ for each $\mu\in\mathcal A$ by \eqref{semi} and $v_i=Av_{i+1}$, or directly for $i=N$. For a unit $e$,
$\E_\mu(e\cdot Y)_+\ge\lambda^2/(2M)$ by Cauchy--Schwarz on the first and third absolute moments. A subgradient $\ell$ of $h$ at $z$ gives
$\E_\mu h(Y)\ge\E_\mu(\ell\cdot(Y-z))_+\ge(c-|z|)|\ell|$.
This bounds slope differences on fixed small balls. Chain along a segment and integrate to get \eqref{quad}.

For $R\ge1$ define, at integer time levels,
\begin{equation}\label{approx}
 b_R(i,x)=R^{-2}\inf_Q\sup_{0\le l\le R^2,\ |z|\le R}
 |v_{i+l}(x+z)-Q(l,z)|,\quad
 Q(l,z)=c+p\cdot z+\tfrac12 z^\top H z-lF(H)
\end{equation}
with $H$ symmetric. Set $b_R=C_*/r$ if $i+R^2>N$. By \eqref{semi} and \eqref{quad}, $b_R\le C_*/r$ always for large fixed $C_*$. The infimum is measurable by a countable dense set and attained by finite-dimensional norm equivalence on the initial ball. For a minimizing polynomial on a complete cylinder, $|H|\le C/r$, $|p-p_x|\le CR/r$ by comparison with the initial affine approximation. Throughout its time range, for all $z$, $w=v-Q$ in relative coordinates satisfies
\begin{equation}\label{coarse}
 |w_l(z)|\le C(R^2+|z|^2)/r,\qquad
 |\partial w_l(z)|\le C(R+|z|)/r .
\end{equation}
Here $\partial$ denotes any semiconvex supporting slope. For the second bound use the first and the lower support inequality at displacements $\pm(R+|z|)e$ along unit directions.

\subsection{An interior gradient bound for the discrete recursion}
If $|w|\le E$ on this cylinder, then in the first half of the time range and half the spatial ball,
\begin{equation}\label{discretegrad}
 |\partial w|\le C(E/R+1/r).
\end{equation}
Along a maximizing policy for $v$, the process $w$ is a submartingale since the conditional increment of $Q$ is nonpositive. At differentiability points,
\begin{equation}\label{gradmart}
 \nabla v_j(z)=\E\nabla v_{j+1}(z+Y)
\end{equation}
under any maximizing law. To verify differentiability on the right, translate by $h e$ and use the same law at the translated point. The right directional derivative of $v_j$ dominates the expected right derivative of $v_{j+1}$, by Lipschitz domination. Add this inequality for $e$ and $-e$. The left side is zero, the sum on the right is nonnegative by semiconvexity. Thus it is zero almost surely for each coordinate direction. The subgradient set projects to a singleton in each coordinate, proving differentiability and equality. Since $\nabla Q$ is affine and time independent, $\nabla w$ is a martingale from a differentiability point. This uses no absolute continuity of the step laws.

For the cylinder based at $(i,0)$ put
$\rho=\min(R-|z|,\sqrt{i+\lfloor R^2\rfloor-j})$ at $(j,z)$.
Let $P$ be the supremum of $\rho|\nabla w|$ over differentiability points, finite by \eqref{coarse}. If positive, start at a point realizing at least $P/2$. Bounded $\rho$ is covered by \eqref{coarse}. Otherwise run $m=\lfloor c_0\rho^2\rfloor$ steps of the maximizing policy, stopping at $\tau$ on first displacement beyond $\rho/4$ or at $m$. For this argument reset $X_0=z$ and denote $w_{j-i+l}$ by $w_l$. We may assume $\rho$ large enough that $m\ge c_0\rho^2/2$. Then
\begin{equation}\label{energy}
 \E\sum_{l<\tau}|\nabla w_l(X_l)|^2
 \le C(E+R/r)^2+C m/r^2 .
\end{equation}
Indeed at the stopping step clip the new value of $w$ to $[-E,E]$, leaving the position unchanged. Before stopping,
\[
 |w_{l+1}(X_l+Y)-w_l(X_l)-\nabla w_l(X_l)\cdot Y|
 \le C(1+|Y|^2)/r
\]
by \eqref{semi}, \eqref{quad} and the coefficient bounds. Clipping is needed only on leaving the large cylinder, requiring $|Y|\ge3\rho/4$. Since $w_l(X_l)\le E$ and $|\nabla w_l(X_l)|\le CR/r$ before stopping, the conditional mean lost by upper clipping is at most
\[
 \frac Cr\E_l[(1+R|Y|+|Y|^2)\ind_{\{|Y|\ge3\rho/4\}}]
 \le \frac Cr(R/\rho^2+1/\rho)=:\gamma_\rho .
\] Lower clipping can only increase the mean. Write $Z$ for the stopped clipped process plus $E$, in $[0,2E]$. The identity
$\E_l|\Delta Z|^2=\E_l\Delta(Z^2)-2Z_l\E_l\Delta Z$
bounds the expected sum of squares by $4E^2+4Em\gamma_\rho$. On $|Y|\le D$ for fixed large $D$ and $\rho\ge4D$ there is no clipping. The truncated second moment matrix is at least $(\lambda-M/D)I\ge\lambda I/2$. Using $(a+b)^2\ge a^2/2-b^2$ in the last increment estimate bounds its conditional square from below on these steps after integration by $c|\nabla w_l|^2-C/r^2$. This proves \eqref{energy}.

Stop the unmodified gradient martingale at $l\wedge\tau$ and average over $0\le l<m$. Terms before exit are bounded by $m^{-1/2}$ times the square root of \eqref{energy}, at most $C_{c_0}(E+R/r)/\rho$. By the maximal inequality the exit probability is at most $Cc_0$. An exit step of size at most $\rho/4$ leaves boundary distance at least $c\rho$, giving contribution $Cc_0P/\rho$. For larger exit steps use \eqref{coarse} and the third moments, at cost at most
$Cm(R/\rho^3+1/\rho^2)/r\le CR/(r\rho)$.
Multiply by $\rho$ and choose $c_0$ small enough to absorb the $P$ term. This bounds $P$ by $C(E+R/r)$, proving \eqref{discretegrad} at differentiability points. The local almost everywhere bound gives the same Lipschitz bound by mollification, hence bounds all supporting slopes, using a slightly enlarged interior region.

\subsection{Improvement on a smaller cylinder}
Fix a smooth even probability density $\chi$ supported on the unit ball and bounded below on the half ball. Use superscripts for convolution at the indicated radius and write $H_i^\rho=D^2v_i^\rho$. For $\rho\ge1$, \eqref{quad} gives
\begin{equation}\label{smooth}
 |v_i^\rho-v_i|\le C\rho^2/r,\qquad |H_i^\rho|\le C/r .
\end{equation}
For a sufficiently large fixed power of two $L$ and $\delta=L^{-4}$, every $\mathcal B$ policy satisfies, for large $R$, $i+(LR)^2\le N$, $m=\lceil2R^2\rceil$,
\begin{equation}\label{improve}
 \begin{split}
 b_R(i,X_i)\le{}&(4L)^{-1} b_{LR}(i,X_i)+C_L/(rR)\\
 &+ C_L\E_i|H_{i+m}^{\delta R}(X_{i+m})-H_i^{\delta R}(X_i)|.
 \end{split}
\end{equation}
For $L\ge4$, $m\le3R^2\le\lfloor(LR)^2\rfloor/2$ and $LR/4+\delta R\le LR/2$. Translate $X_i$ to zero, put $D=b_{LR}(i,0)$ and take a minimizing $Q$ there. Let
$\Omega=\sup_{|z|\le LR/4}|H_{i+m}^{\delta R}(z)-H_i^{\delta R}(0)|$.
Define $Q'$ at time $m$ by adding to $Q(m,\cdot)$ the quadratic Taylor polynomial at zero of $(v_{i+m}-Q(m,\cdot))*\chi_{\delta R}$. Extend with the time slope in \eqref{approx} for its new Hessian. On $|z|\le LR/4$,
\begin{equation}\label{slice}
 |v_{i+m}(z)-Q'(m,z)|\le C(\delta L D R^2+\delta R/r+L^2R^2\Omega).
\end{equation}
Convolving the difference costs at most $C\delta R(LRD+1/r)$ by \eqref{discretegrad}. Its convolved Hessian oscillates from the center by at most $2\Omega$. This proves \eqref{slice} without a constant bias from convolution of $Q$.

Through time $m$ on $|z|\le LR$, $|Q'-Q|\le C L^4\delta^{-2}D R^2$ since the convolved error has derivatives at zero up to order two bounded by $CDL^2R^2(\delta R)^{-j}$ at order $j$ and $F$ is Lipschitz. Globally
$|v_{i+l}(z)-Q'(l,z)|\le C_L(R^2+|z|^2)/r$
for $0\le l\le m$. Indeed the new Hessian is $H_{i+m}^{\delta R}(0)$, the slope differs from the original center slope by at most $C_LR/r$ by \eqref{coarse}, and the center value at time $m$ differs from $v_{i+m}(0)$ by $O((\delta R)^2/r)$ by \eqref{smooth} and the analogous bound for $Q$.

From any $l\le R^2$, $|z|\le R$, stop at time $m$ or first exit from the ball of radius $LR/4$. The polynomial $Q'$ solves the same recursion as $v$. For $W=v-Q'$ in relative coordinates, the stopped expectations satisfy
\[
 \E_{\pi_{Q'}} W_\tau\le W_l(z)\le \E_{\pi_v} W_\tau .
\]
Here $\pi_v$ maximizes $v$, and $\pi_{Q'}$ uses a constant law attaining the support function for $D^2 Q'$. These inequalities follow from the two martingale and supermartingale comparisons, with integrability given by the global quadratic bound.

For either policy, the event $\mathcal J$ of a jump over $R$ through stopping has probability at most $C/R$. The stopped position $Z$ satisfies
$\E[(R^2+|Z|^2)\ind_{\mathcal J}]\le C_LR^2\Prob(\mathcal J)+CmM/R\le C_LR$
by charging overshoot to the tail second moments of all steps. The resulting cost is $C_LR/r$. Exit with no such jump has probability at most $C_d e^{-cL}$ by applying the exponential supermartingale bound of Lemma~\ref{transfer} to each coordinate of the truncated process at both signs of $1/R$, now stopped on crossing. This uses unconditional truncation before restricting to the no-large-jump event. Such exits remain in the large cylinder. On all other paths use \eqref{slice}. Dividing by $R^2$ gives
\[
 b_R(i,0)\le C(\delta L+L^4\delta^{-2}e^{-cL})D+C_L/(rR)+CL^2\Omega .
\]
With $\delta=L^{-4}$ the first coefficient is at most $1/(8L)$ for large $L$.

On a slightly larger ball $H_{i+m}^{\delta R}$ has Lipschitz constant at most $CL^2D/(\delta^3R)$ by three derivatives of the convolved difference. Thus on a ball of radius $\eps_L R$ about a maximizer the difference is at least $\Omega-D/(8CL^3)$ for sufficiently small fixed $\eps_L$. The conditional probability of reaching that ball at time $i+m$ under any $\mathcal B$ policy is at least $c_L>0$. Indeed with center $z_*$, $s_0=\kappa_L^2R^2$, $S=t+s_0$, the function
\[
 h=(s_0/S)^{d\Lambda/(2\lambda)}e^{-|z-z_*|^2/(2\lambda S)}
\]
satisfies for $\Sigma\in\Gamma$, $y=z-z_*$,
\[
 \frac{h_t-\tr(\Sigma D^2h)/2}{h}
 =\frac{\tr\Sigma-d\Lambda}{2\lambda S}
 +\frac{\lambda |y|^2-y^\top\Sigma y}{2\lambda^2 S^2}\le0 .
\]
Subtract the initial exterior maximum $\exp(-\eps_L^2/(2\lambda\kappa_L^2))$. At time $m$ at zero the unshifted value is at least $c_L'\kappa_L^{d\Lambda/\lambda}$ for $\kappa_L\le1$. Spatial third and temporal second derivative bounds $CS^{-3/2}$ and $CS^{-2}$ give total discrete error $C/\sqrt{s_0}$ when $s_0\ge1$. Choose $\kappa_L$ sufficiently small, then $R$ large. It follows that
$\Omega\le c_L^{-1}\E_i|H_{i+m}^{\delta R}(X_{i+m})-H_i^{\delta R}(0)|+D/(8CL^3)$,
proving \eqref{improve}.

\subsection{Laws with matching covariance}
Take the power of two $R_0\in[\sqrt r,2\sqrt r)$ and
$\mathcal R=\{2^jR_0:j\ge0,\ 2^jR_0\le r\}$.
Assume $r$ large enough for \eqref{improve} and $\delta R_0\ge1$. Bounded $r$ follows by accumulating the one-step estimate for $g$ by contraction. Put
\[
 U_i(x)=r^{-2}+\sum_{S\in\mathcal R} b_S(i,x)/S .
\]
For matched $\mu\in\mathcal A$, $\nu\in\mathcal B$, let $P_\mu,P_\nu$ denote their translation averages. For $\rho=\delta R$ or $2\delta R$, $R\in\mathcal R$, we claim
\begin{equation}\label{matching}
 |D^j(P_\mu-P_\nu)v_{i+1}^\rho(x)|\le C_L \rho^{-j}U_i(x),\qquad j=0,2 .
\end{equation}
Fix $0\le i<N$ and $x$ and suppress these arguments in $b_T$. Use the time-1 slice $Q_T$ of the minimizing polynomial at scale $T\in\mathcal R$. For incomplete cylinders use the affine part of a lower support at time $i+1$. By \eqref{quad} and polynomial norm equivalence,
\begin{align*}
 \sup_{|z|\le T}|v_{i+1}(x+z)-Q_T(z)|&\le C T^2 b_T,\\
 |D^h(Q_{2T}-Q_T)(0)|&\le C T^{2-h}(b_T+b_{2T}),\qquad h=0,1,2 .
\end{align*}
Set $V(z)=D^j v_{i+1}^\rho(x+z)$, $P_T=D^j(Q_T*\chi_\rho)$ in this paragraph only. Write $\mathcal T_2$ for the Taylor polynomial at zero through order two. For $T\ge R$, $|z|\le T/2$, $0\le h\le3$,
\[
 |D^h(V-P_T)(z)|\le C_L\rho^{-j-h}T^2 b_T .
\]
For $|y|\le R/4$ apply this at $h=3$ to $V-P_R$, giving $|V(y)-\mathcal T_2 V(y)|\le C_L\rho^{-j}|y|^3 b_R/R$. Otherwise if possible take the smallest $S\in\mathcal R$ with $|y|\le S/4$. Then $S/8<|y|\le S/4$. Decompose the remainder as
\[
 (V-P_S)(y)+(P_S-P_R)(y)-\mathcal T_2(V-P_R)(y).
\]
The outside terms cost $C_L\rho^{-j}S^2(b_S+b_R)$ since $R/\rho$ is fixed. In the middle telescope adjacent scales. For $j=0$ use the coefficient estimates at distance at most $|y|+\rho$, and for $j=2$ the constant Hessian difference. Each pair costs at most $C_L\rho^{-j}S^2(b_T+b_{2T})$. Divide by $|y|^3$ and use $1/S\le1/T$.

If no $S$ exists then $|y|\ge r/8$. Subtract the affine approximation at $x$ in \eqref{quad}. Its contribution to the Taylor remainder after convolution and differentiation is zero. The remaining convolved derivative at $y$ is bounded by $C\rho^{-j}(|y|^2+\rho^2+1)/r$ and the center derivatives of orders $j+h$ by $C\rho^{2-j-h}/r$ for $0\le h\le2$. This costs $C_L\rho^{-j}|y|^3/r^2$. Altogether the remainder is bounded by $C_L\rho^{-j}|y|^3 U_i(x)$. Since $\mu$ and $\nu$ integrate $\mathcal T_2V$ identically, \eqref{matching} follows.

\subsection{The smoothed Hessian along the comparison path}
If $B^N g(x)\le v_0(x)$ the upper comparison at $x$ is immediate. Otherwise take any $\mathcal B$ policy from $X_0=x$ with $\E g(X_N)-v_0(x)\ge0$. Set
$S_*=\E\sum_{i<N}U_i(X_i)$ and $Z_i=H_i^\rho(X_i)$, $\rho=\delta R$. Given the history match the conditional law $\nu_i$ by $\mu_i\in\mathcal A$ and hold both fixed as functions of the spatial argument. Then
\[
 d_i(z)=v_i(z)-P_{\mu_i}v_{i+1}(z)\ge0 .
\]
At $h=2\rho$ telescope the identity
\[
 d_i^h(X_i)=v_i^h(X_i)-\E_i v_{i+1}^h(X_{i+1})+
 (P_{\nu_i}-P_{\mu_i})v_{i+1}^h(X_i).
\]
The unsmoothed endpoint difference is nonpositive in expectation. Hence by \eqref{smooth} and \eqref{matching},
$\E\sum_{i<N}d_i^{2\rho}(X_i)\le C_L S_*+C\rho^2/r$.
The kernel satisfies $|D^2\chi_\rho|\le C\rho^{-2}\chi_{2\rho}$. Positivity of $d_i$ and \eqref{matching} at order two therefore give
\begin{align*}
 \E_i Z_{i+1}-Z_i
 &=D^2(P_{\nu_i}-P_{\mu_i})v_{i+1}^\rho(X_i)-D^2 d_i^\rho(X_i),\\
 \E\sum_{i<N}|\E_i Z_{i+1}-Z_i|
 &\le C_L(S_*/R^2+1/r).
\end{align*}
For any $1\le m\le N$, the squared matrix norm (Frobenius norm) satisfies
\[
 \E\sum_{i+m\le N}|Z_{i+m}-Z_i|^2
 \le C_L m(r^{-2}+S_*/(rR^2)).
\]
Expand into a difference of squares and a cross term with $Z_i$. The first part leaves at most $m$ terminal terms. Each conditional drift enters the cross terms at most $m$ times with multiplier bounded by $C/r$ by \eqref{smooth}.

Set $Y_R=R^{-1}\E\sum_{i<N}b_R(i,X_i)$. If $m>N$ there are no complete larger cylinders. On complete larger cylinders use \eqref{improve} with $m=\lceil2R^2\rceil$. By Cauchy--Schwarz the accumulated Hessian term after division by $R$ is at most
\[
 C_L\frac{\sqrt{Nm}}R(r^{-2}+S_*/(rR^2))^{1/2}
 \le C_L(1+\sqrt{r S_*}/R).
\]
At most $(LR)^2+1$ incomplete terms cost $C_L R/r$ after division. Consequently
\[
 Y_R\le\tfrac14 Y_{LR}+C_L(1+\sqrt{r S_*}/R+r/R^2).
\]
When $LR>r$ omit the first term by $Y_R\le Cr/R\le CL$. Since $L$ is a power of two and $R_0\ge\sqrt r$, summing with $S_*=N/r^2+\sum_R Y_R$ gives
\[
 S_*\le C_L(1+\log r)+C_L\sqrt{S_*},\qquad S_*\le C_L(1+\log r).
\]
Finally telescope the smoothed values at $\rho=\delta R_0$, using $d_i^\rho\ge0$, \eqref{smooth} and \eqref{matching}. We get
$\E g(X_N)-v_0(x)\le C_L S_*+C_L R_0^2/r$.
Take the supremum and exchange the families for the opposite direction. This proves Proposition~\ref{block}.

\section*{Use of AI and formal verification}
\begingroup\small
OpenAI Codex organized the author's research notes and drafted the English manuscript. It suggested improvements to the arguments and exposition, helped develop and check proofs and counterexamples, and assisted with the Lean 4 code used for formal verification. It also helped check references and numerical examples.

\smallskip\noindent
The Lean 4 project (v52) includes formal proofs corresponding to all ten numbered statements, including the threshold in Theorem~\ref{main}. The kernel checks the formal proofs. The correspondence between the formal statements and the paper requires mathematical review.
\par\endgroup

\clearpage
\phantomsection
\pdfbookmark[1]{References}{references}
\end{document}